\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[a4paper,margin=28mm,headheight=15pt,top=28mm,bottom=28mm]{geometry}
\usepackage{xcolor,tikz,microtype,fancyhdr,enumitem}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{183553}
\definecolor{sea}{HTML}{006F73}
\definecolor{rust}{HTML}{A84726}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The cost of public discussion on noisy networks},pdfauthor={Mark Gladden - Astra 6.3},pdfsubject={CS043. Binary sources, common keys and simultaneous tests},pdfkeywords={interactive communication, distributed testing, information theory, binary sources}}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[2]\emergencystretch=2em
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}

\newcommand{\E}{\mathbb E}
\newcommand{\cB}{\mathcal B}

\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\KL}{D}

\newcommand{\atanh}{\operatorname{arctanh}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\parttitle}[2]{\clearpage\phantomsection\noindent{\large\sffamily\bfseries\color{sea}#1}\par\smallskip\noindent{\LARGE\bfseries\color{ink}#2\par}\medskip\addcontentsline{toc}{part}{#1. #2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{sea}\sffamily\small INFORMATION THEORY \quad / \quad DISTRIBUTED INFERENCE}\par
\vspace{6mm}
{\color{ink}\LARGE\bfseries The cost of public discussion\\[3pt] on noisy networks\par}
\vspace{3mm}
{\large Binary sources, common keys and simultaneous tests\par}
\vspace{5mm}
Mark Gladden - Astra 6.3\par
{\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\end{center}
\begin{abstract}
A network observes independent pairs of correlated random variables, one pair per edge. When can the terminals process the edges separately without losing performance? We give exact rate regions for two tasks and show how one change to the testing problem breaks the separation. For a single secret key shared by any specified set of trusted terminals, the full vector of public communication rates follows from two-terminal regions and a linear program. For a single test against a family of partition-independence alternatives, one vector of edge allocations determines every attainable miss exponent simultaneously. With hard budgets, the overlap with an ideal key or the null acceptance probability decays exponentially outside the corresponding region, uniformly in the number of messages. Both proofs use a common entropy inequality whose error constants depend on the network and source alphabet sizes alone. We also evaluate the total-cost input to both formulas for binary pairs by solving a signed free-boundary problem, and prove both symmetric conjectures of Liu, Cuff and Verd\'u. For positive dependent binary laws off the symmetry axes the excess discussion at maximum key is of inverse-square order in the message count. When a test must detect one unknown edge losing its correlation, a cycle permits a strict saving even with positive binary symmetric noise. We determine the unrestricted price for perfectly shared edges and bound it for noisy binary edges.
\end{abstract}
\medskip
\noindent{\color{ink}\bfseries A first comparison in bits.}
Three stations observe the three independent edges of a triangle. On each edge the two readings are fair bits with crossover probability $0<p<1/2$. Suppose the stations want the same miss exponents as a statistician who sees all six readings, with false alarms tending to zero. How many bits per observation must they exchange?

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \xx/\mode/\desc/\price in {0/0/{Known isolated vertex}/{2},5/1/{Unknown isolated vertex}/{3},10/2/{One unknown broken edge}/{[2,\,2+h_2(p)]}}{
\begin{scope}[xshift=\xx cm]
\coordinate (a) at (0,1.38);\coordinate (b) at (-1,0);\coordinate (c) at (1,0);
\draw[ink,line width=1pt] (a)--(b)--(c)--cycle;
\ifnum\mode<2
\draw[white,line width=3pt] (b)--(a)--(c);
\draw[rust,dashed,line width=1.3pt] (b)--(a)--(c);
\else
\draw[white,line width=3pt] (b)--(c);
\draw[rust,dashed,line width=1.3pt] (b)--(c);
\fi
\foreach \p in {a,b,c}{\filldraw[draw=ink,fill=white,thick] (\p) circle(3.2pt);}
\ifnum\mode=0\node[above=1pt,sea] at (a){fixed};\else\node[above=1pt,sea] at (a){3 possibilities};\fi
\node at (0,-.43){\desc};
\node[ink] at (0,-.95){$\price$\enspace bits};
\end{scope}}
\end{tikzpicture}
\end{center}
\noindent Dashed edges lose their correlations. Each picture shows one possible alternative. The interval in the last column brackets the optimum. Its upper end is strictly below three. Here $h_2(p)$ is the binary entropy in bits.
\clearpage
\tableofcontents\thispagestyle{plain}
\par\bigskip
\noindent\textbf{Reading paths.} For the network formulas start in Section~\ref{sec:main}. For the binary evaluation start in Section~\ref{sec:binary} after reading the local definitions. Sections~\ref{sec:repair}--\ref{sec:factor} contain the shared converse. Section~\ref{sec:cycles} returns to the triangle.
\par\medskip
\noindent\textbf{Dependencies.} Section~\ref{sec:local} gives the finite-message coding arguments. Part I uses only that local theory. Part II proves a bound for arbitrary selected execution laws, then derives the key theorem. Part III applies the same bound to testing. The single-edge forest converse uses the partition theorem. Only the binary evaluations and examples need Part I.
\clearpage
\phantomsection
\addcontentsline{toc}{section}{Notation and proof guide}
\markboth{Notation and proof guide}{}
\noindent{\LARGE\bfseries\color{ink}Notation and proof guide}\par
\medskip
\noindent The same edge can be used to produce a shared string or to test for a broken correlation. Extracting the string costs $r_e(t)$ units of discussion. Sending enough information to test at exponent $t$ costs $s_e(t)=t+r_e(t)$. The network determines which edge allocations can be used together.

\medskip
\newcommand{\guidehead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\smallskip}
\newenvironment{terms}{\par\noindent\small\renewcommand{\arraystretch}{1.18}\begin{tabular}{@{}p{.273\linewidth}@{\hspace{.025\linewidth}}p{.69\linewidth}@{}}}{\end{tabular}\par}
\guidehead{Local charges \enspace\textnormal{Sections 1--2}}
\begin{terms}
$\mu_e,\ I_e$ & Joint law and mutual information on edge $e$.\\
$U,\ J,\ S_U$ & List of auxiliary messages, decrease in mutual information and information revealed about the pair.\\
$i_X,i_Y$ & Discussion charged to each end. Their sum is $S_U-J$.\\
$\cD_e,\ t_e$ & Feasible triples of gain and directional costs, and the gain allocated to the network.
\end{terms}
\guidehead{Binary pairs \enspace\textnormal{Part I}}
\begin{terms}
$\rho,\ a,b,\ Z$ & Interaction, two signed tilts and normalizer $1+\rho ab$.\\
$u,v,\ r$ & Larger and smaller absolute tilts, and signed interaction $\rho\,\operatorname{sign}(ab)$ off the axes.\\
$V_\lambda,\ c(v)$ & Support at price $\lambda$ for $J-\lambda S_U$, and the boundary at which splitting stops.\\
$r_m(I),\ r(I)$ & Minimum discussion at maximum key with the prescribed $m$-message budget and with unrestricted interaction.
\end{terms}
\guidehead{The network and the converse \enspace\textnormal{Part II}}
\begin{terms}
$A,\ k,\ R_v,\ y_v$ & Active set, key rate, total budget at vertex $v$ and its share of the reconstruction discussion.\\
$S,\ F,\ T$ & Public seed, message record and a transcript that can include an appended local output.\\
$P,\ Q,\ d$ & Original and selected execution laws, with $D(Q\Vert P)\le d$. The error constants in Theorem~\ref{th:factor} are uniform in the atom probabilities.\\
$\theta,\ a_v,\ \lambda_B$ & Key price, vertex prices and subset weights in \eqref{eq:cover}. The subset weights are distinct from the price in Part I.
\end{terms}
\guidehead{Testing \enspace\textnormal{Part III}}
\begin{terms}
$\cP_j,\ \partial\cP_j$ & A partition alternative and the edges crossing it.\\
$\beta_j,\ E_j$ & Miss probability and required exponential rate of decay.\\
$W(G,I)$ & Maximum total weight of a forest at edge weights $I_e$.\\
$p_e,\ h_2(p_e)$ & Binary crossover probability and noise entropy in bits.
\end{terms}

\par\medskip
\noindent\small\textbf{Units.} Logs are natural unless bits are indicated. To convert from nats to bits divide both rates and exponents by $\log 2$. The binary linear constructions count actual transmitted bits.
\normalsize\clearpage

\section{Two uses of one edge cost}\label{sec:main}

Each station in the triangle has exactly the same distribution of readings under every hypothesis. Even an entire block at one station carries no evidence of a broken correlation. The question is which comparisons must be paid for, and whether one message can serve more than one comparison. A cut and a single broken edge give different answers even on this small graph.

\subsection{The source and public channel}
Let $G=(V,E)$ be a fixed finite undirected loopless multigraph with at least one vertex. Parallel edges are indexed separately. An edge $e=uw$ has law $\mu_e$ on a finite pair $(X_e,Y_e)$, observed respectively at $u,w$. Different edges are independent. Write $I_e=I(X_e;Y_e)$, $I=(I_e)_{e\in E}$ and use vector intervals such as $[0,I]$ componentwise. At blocklength $n$ the vertices receive $n$ independent copies. They have independent private randomness and an independent finite public seed $S$. A public message is a function of its sender's local data, seed, private randomness and earlier messages. Everyone hears it. The edges describe the observations. Any vertex may speak to the whole network, including across components.

Charge sender $v$ the sum $b_v$ of log alphabet sizes over its slots. The sender sequence and alphabets are fixed in advance at each $n$, with finitely many slots and no uniform bound in $n$. If the independent seed selects the schedule, a hard individual budget bounds the corresponding sum for every seed. In the total-cost model a single $b$ bounds the total for every seed. A sender's identity, stopping or silence cannot convey uncharged information. The full message record is $F$, and the public view is $(S,F)$. All randomness is independent of the observations, and the private tapes are mutually independent and independent of $S$. Local outputs may use everything available at their vertex. Rates are per copy. We use natural logarithms unless bits are specified. Conversion applies to rates, entropies and exponents together. Write $h_2(p)=-p\log_2 p-(1-p)\log_2(1-p)$, with $0\log 0=0$. We use $D(Q\Vert P)=\E_Q\log(\dd Q/\dd P)$ for relative entropy, infinite unless $Q\ll P$.

\subsection{The local experiment}
For one pair write $U=(U_1,\ldots,U_m)$ for a finite list of auxiliary messages. Each conditional kernel uses only its sender's symbol and previous messages. Constant messages allow either starting order. Put
\begin{align}
 J&=I(X;Y)-I(X;Y\mid U), & S_U&=I(U;X,Y),\label{eq:JS}\\
 i_X&=I(U;X\mid Y), & i_Y&=I(U;Y\mid X).\nonumber
\end{align}
For an $X$ message, the decrease in conditional mutual information is its information about $Y$ given the past, by the local Markov condition. Its contribution to $i_X$ is the difference between the information about $X$ and that about $Y$. Its contribution to $i_Y$ vanishes. Interchanging the roles at $Y$ messages gives $0\le J\le I(X;Y)$ and $S_U=J+i_X+i_Y$.

Let $\cD_e$ be the closed convex region in the nonnegative orthant generated by $(J,i_X,i_Y)$ with key coordinate decreased down to zero and communication coordinates increased. Liu, Cuff and Verd\'u (LCV) \cite[Theorems 1--2]{lcv} give this two-terminal region. We give the local argument in Section~\ref{sec:local}. The unrestricted region uses the closure of the union over all finite lengths. At a prescribed positive length we specify the first speaker and alternate, allowing constant padding. Define
\begin{equation}\label{eq:cost}
 r_e(t)=\min_{(t,x,y)\in\cD_e}(x+y),\qquad
 s_e(t)=t+r_e(t),\qquad 0\le t\le I_e .
\end{equation}
We extend costs by $+\infty$ outside their domains. They are convex, nondecreasing and finite on their intervals, vanish at zero, and are lower semicontinuous. Indeed $i_X\le H(X\mid Y)$ and $i_Y\le H(Y\mid X)$, so the generating triples and their closed convex hull lie in a compact box. Adding the closed disposal cone to that compact hull gives a closed set. Intersecting with the box and $t\ge0$ leaves a compact convex core generating the whole region. Minimization on these sections and subsequence compactness give attainment and lower semicontinuity. Full revelation of one symbol gives $J=I_e$. Convexity gives continuity in the interior and bounds each endpoint limsup by the endpoint value by interpolation with a fixed interior point. Thus both costs are continuous on $[0,I_e]$. When $I_e=0$ the only allocation is zero.

A second interpretation comes from testing the pair law against the product of its marginals. A miss means accepting the null under the alternative. Its exponent is the limiting lower negative log miss probability per copy. The finite-message construction of Xiang and Kim \cite{xk,xiang} attains rate $S_U$ and miss exponent $J$ with null acceptance tending to one. Section~\ref{sec:local} details the indexing and gives the proof. To see that the resulting closed cost is $s_e(t)$, any finite mixture of auxiliaries with average gain $J'>t$ can be diluted by a fraction $1-t/J'$ of silence. This reduces its key discussion cost $r'$ to $(t/J')r'$ and gives testing cost $t+(t/J')r'$. For a sequence approaching $(t,r_e(t))$ after disposal, dilute only when the gain exceeds $t$. Gains below $t$ then approach it from below, and the limiting upper cost is at most $s_e(t)$. Conversely each achieved pair $(J,S_U)$ has $S_U\ge s_e(J)$, and monotonicity, convexity and lower semicontinuity preserve the inequality under disposal, mixing and closure. Section~\ref{sec:test} proves necessity for arbitrary tests.

\subsection{One common key}
Fix $A\subseteq V$, $|A|\ge2$. Every active vertex in $A$ produces a key in a set of size $M$. All other vertices are trusted helpers. They need neither learn the key nor be kept ignorant of it. The outside observer sees $(F,S)$ only. Fix an active vertex called the root and denote its output by $K$. Require agreement with probability tending to one and
$\TV(P_{KFS},\operatorname{Unif}_M\otimes P_{FS})\to0$.
Here $\TV$ is half the $\ell^1$ distance, and agreement means equality of all the active outputs. The root secrecy defect is the displayed distance. The achievable rates have $\liminf n^{-1}\log M\ge k$ and $\limsup b_v/n\le R_v$. The limits are along protocols for all sufficiently large blocklengths. We take closures, equivalently choosing increasingly accurate approximations along a diagonal sequence. A \emph{rate-silent} vertex has $R_v=0$, allowing $b_v=o(n)$. A \emph{strictly silent} vertex sends no messages at any blocklength. Let
\[
 \cB_A=\{B\subset V:B\ne\varnothing,\ A\not\subseteq B\},\qquad
 y(B)=\sum_{v\in B}y_v .
\]
An edge contained in $B$ has both endpoints in $B$. Sections~\ref{sec:factor} and~\ref{sec:key} also allow an independent block $W_U$ observed identically by all members of a set $U$. Such a block contributes up to $H(W_U)$ to the available load, with no local discussion charge.

\begin{theorem}[Individual discussion rates]\label{th:key}
A nonnegative tuple $(k,(R_v))$ is achievable exactly when there are triples $(t_e,r_{eu},r_{ew})\in\cD_e$ and $y_v\ge0$ satisfying
\begin{align}
 y(B)&\ge\sum_{e\subseteq B} t_e &&(B\in\cB_A),\label{eq:omni}\\
 k&\le\sum_e t_e-y(V),&
 R_v&\ge y_v+\sum_{e\ni v}r_{ev}.\label{eq:key}
\end{align}
For hard budgets, if $(n^{-1}\log M,(b_v/n)_v)$ stays a fixed positive distance outside the region, its overlap with ideal uniform agreeing outputs, defined in \eqref{eq:overlap}, decays exponentially.
\end{theorem}

The quantities $t_e$ measure how much common randomness to distill at each pair. The $y_v$ pay for all active vertices to reconstruct the resulting strings. Even a terminal that sees several noisy readings at once cannot use them jointly to enlarge this region.

Call $\lambda$ a fractional partition if it covers every vertex with total weight one. Let $\Lambda_A$ be the set of weights $\lambda_B\ge0$ on $\cB_A$ with $\sum_{B\ni v}\lambda_B=1$ at every vertex. Write
\[
 C_A(t)=\min_{\lambda\in\Lambda_A}
 \sum_{e\in E}\Big(1-\sum_{B\supseteq e}\lambda_B\Big)t_e .
\]
\begin{cor}[Total discussion]\label{cor:total}
The exact minimum total rate for $0\le k\le C_A(I)$ is
\begin{equation}\label{eq:total}
 R_{\rm key}(k)=\min_{0\le t\le I,\ C_A(t)\ge k}\sum_e s_e(t_e)-k .
\end{equation}
Above this range no rate suffices.
\end{cor}

\subsection{One acceptance decision}
Under the null the one-copy law is $P$ on all vertex observations $Z_V$. Fix a nonempty finite family of partitions $(\cP_j)_{j=1}^m$ of $V$. For each $j$, the alternative law is
\[
 P^{(j)}=\bigotimes_{C\in\cP_j}P_{Z_C}.
\]
Thus the edges crossing $\cP_j$, denoted by $\partial\cP_j$, lose their correlations. Every other pair retains its law. The same local maps and randomness laws are used under every hypothesis. A designated vertex accepts or rejects the null. Let $p$ denote the null acceptance probability and $\beta_j$ the acceptance probability under alternative $j$. The hard charge $b$ is the sum over slots, maximized over seeds. There is one decision for the entire family and no announcement of $j$. The alternative on a block is $(P^{(j)})^{\otimes n}$. Require $p\to1$, $\limsup b/n\le R$ and $\liminf n^{-1}\log(1/\beta_j)\ge E_j$.

\begin{theorem}[One test for all partitions]\label{th:test}
For $m\ge1$ the attainable nonnegative vectors are precisely those for which a \emph{single} $t\in[0,I]$ satisfies
\begin{equation}\label{eq:test}
 R\ge\sum_e s_e(t_e),\qquad E_j\le\sum_{e\in\partial\cP_j}t_e\quad\text{for every }j.
\end{equation}
The same region holds under the weaker requirement $\liminf p>0$. If the point $(b/n,(n^{-1}\log(1/\beta_j))_j)$ stays a fixed positive distance outside the region, $p$ vanishes exponentially. We may take $p>0$ in this statement since $p=0$ already satisfies the bound.
\end{theorem}

The centralized exponents are the relative entropies. Indeed the normalized log likelihood ratios converge jointly under the null to these means by the law of large numbers. Thresholding all of them just below their means gives the stated exponents by change of measure. Conversely an acceptance event of probability bounded below under the null retains positive mass where any specified log likelihood ratio per copy is at most its mean plus an arbitrarily small constant. Integrating the inverse likelihood ratio on that intersection gives the reverse bound.

At the centralized exponents $D(P\Vert P^{(j)})=\sum_{e\in\partial\cP_j}I_e$, each edge crossed by at least one alternative must be saturated. The price is the sum of $s_e(I_e)$ over the union of the cuts. If the partition were announced, the worst price would be the largest single cut sum. On a tree of $m$ identical informative edges with one alternative for each single-edge cut, the ratio is $m$. The vector constraint makes an operational difference even on a path.

\subsection{What changes on cycles}
On a triangle of informative pairs, removing one edge leaves its endpoints connected by informative edges. This change of law cannot be expressed as independence across a partition. For an unknown single broken edge, Theorem~\ref{th:forest} gives an exact maximum-weight-forest formula for perfectly shared observations. For symmetric binary noise, Theorem~\ref{th:noise} gives a strict saving over separate comparisons on every graph with a cycle. We distinguish the unrestricted bounds from an equality that requires a specified linear architecture.

\subsection{Relation to previous work}
LCV \cite{lcv} give the local operational and marginal-concavity reductions. Their Conjecture~1 concerns the entire symmetric rate curve. Appendix F proposes a stronger affine inequality as Conjecture~2. We prove this inequality by excluding other global maxima. A separate signed differential equation evaluates the envelope away from symmetry. Both arguments use the same axis contact. The second needs only its one-dimensional characterization. Tyagi \cite[Theorem 9]{tyagi} obtained the symmetric maximum-key endpoint, and LCV already give the binary one-way endpoint criterion and symmetric low-rate slope. The distinction between a fixed slope and limiting efficiency will matter in Section~\ref{sec:endpoint}.

Marginal concavification and fine alternating splits have precedents in distributed computation and information complexity \cite{mi,bgpw,dfhl}. In particular the cubic loss argument and an inverse-square interaction penalty occur for zero-error AND in \cite[Sect.~7.9]{bgpw}. Here the terminal condition at maximum key permits all four deterministic-variable edges. At intermediate prices even interior posteriors can be stopping points. Our horizon comparisons keep a single binary law fixed. For round separations with varying sources and for related finite-message information ratios see \cite{gs,liu}.

Public discussion from correlated sources goes back to Maurer and to Ahlswede and Csisz\'ar \cite{maurer,ac93}. The multiterminal formulation of Csisz\'ar and Narayan \cite{cn} and the mutual dependence approach of Chan and Zheng \cite{cz} explain the role of reconstruction and fractional partitions. For pairwise independent networks, unrestricted discussion and the limitations of tree routing are studied in \cite{pin,lai}. Rate bounds and exact cases for observations shared identically appear in \cite{chanrates,minimal,chan}. In particular \cite[Theorem 1 and Corollary 2]{chan} gives individual bounds and a shared-source total-rate formula. Zhou, Chan and Yeung \cite{zcy} characterize individual discussion at maximum key for a class of pairwise independent networks. Here we need a converse for distinct noisy readings, arbitrary interleaving, and a different price for each physical sender. We restrict helpers to be trusted and the observer to see only the public record.

We use crossed conditioning \cite{br,lcv,hadar}, change of measure including the fixed-round key converse of \cite[Theorem 10 and Corollary 11]{tw}, and an adaptation of Suruga's reconstruction \cite{suruga}. The changes needed for the network are the treatment of stochastic local kernels after grouping vertices and a weighted entropy decomposition in an order that permits those simulations. The estimates are uniform over all finite message counts at each blocklength. Section~\ref{sec:test} places the testing result in the literature on compound alternatives, conditional independence and multiple detectors. Our assertion there concerns one allocation for changing partitions and a single decision. It makes no demand for simultaneous keys.

\section{The two local coding arguments}\label{sec:local}
We give details so that the cost and exponent conventions can be checked without importing a converse for a different model. Fix $m<\infty$. In slot $j$ write $A_j$ for the sender's variable and $B_j$ for the other one, and put
\[
 d_j=I(U_j;A_j\mid U_{<j}),\qquad e_j=I(U_j;B_j\mid U_{<j}).
\]
By locality $d_j\ge e_j$, $\sum_j d_j=S_U$, and $\sum_j e_j=J$. The two directional costs are the sums of $d_j-e_j$ over the slots of each party.

\begin{prop}[Finite auxiliary coding]\label{prop:local}
For each fixed list $U$, the two terminals can generate a key at rate $J$ with directional public costs $i_X,i_Y$ and vanishing agreement and total variation errors. They can also test independence at exponent at least $J$ with total rate $S_U$ and null acceptance tending to one. The key code uses $m$ slots. The test may add two decision flags.
\end{prop}

\subsection{Building a common path}
The key construction is an argument for the inner bound of \cite[Theorem 1]{lcv}. The testing construction follows \cite{xk,xiang,kpd}. For clarity, the exponent uses the \emph{other} terminal's index, as in \cite[Theorem 3.2, (3.3)]{xiang} and \cite[Remark 2, (45)]{kpd}. The sender index repeated in the printed \cite[Theorem 2, (3)]{xk} would give the communication sum. See also Remark~2 and (4) there. We specify the full history in the sampling law below.

Fix a small rate slack $\xi>0$. Use separate $\ell^1$ tolerances. If $\epsilon_{j-1}$ is the incoming joint tolerance at stage $j$, use $\delta_j$ for the sender's search and $\epsilon_j$ for the outgoing joint check, with
\[
 0<\epsilon_0<\delta_1<\epsilon_1<\cdots<\delta_m<\epsilon_m<\xi.
\]
Choose the final tolerance small enough for every type exponent below to have error at most $\xi$. For each stage in reverse order choose $\delta_j$ and then $\epsilon_{j-1}$ sufficiently small for the conditional product estimate below. These tolerances are fixed before $n$ grows. At every prefix of indices, with corresponding sequences $u_{<j}^n$, generate $\lceil\exp(n(d_j+2\xi))\rceil$ independent candidates from
\[
 \prod_{i=1}^n P_{U_j\mid U_{<j}}(\,\cdot\mid u_{<j,i}).
\]
The channel is obtained by averaging the sender kernel under $P_{A_j\mid U_{<j}}$. Generate different lists with fresh randomness. First imagine both parties always know the chosen indices. The sender chooses the first candidate jointly typical with its own block and that prefix, declaring failure if none exists. Use a default index on failure and local default rules at all undefined histories.

Here typicality means empirical frequencies close in $\ell^1$ to the specified law, with zero counts on impossible symbols. We recall the estimates needed to justify sequential use. On any fixed alphabet there are at most $(n+1)^{|\mathcal Z|}$ types of $n$ symbols from $\mathcal Z$. Multinomial counting gives $\exp(nH(\nu)+O(\log n))$ words of type $\nu$, uniformly by Stirling's formula. For words with fixed conditioning sequences, multiplying the counts within each cell gives the conditional version. Thus under an independent product channel $P_{U_j\mid U_{<j}}$, a specified joint type $\nu$ of candidate, prefix and sender, consistent with the given words and supported on the null support, has log probability
\[
 -n I_\nu(U_j;A_j\mid U_{<j})
 -n D(\nu_{U_j\mid U_{<j}}\Vert P_{U_j\mid U_{<j}}\mid\nu_{U_{<j}})
 +O(\log n),
\]
where conditional divergence is averaged over the law after the last bar. Given typical prefix and sender, round the target conditional counts within each cell to integers, preserving their sum and zeros. This incurs $O(1/n)$ error in joint frequencies in addition to the input error. Continuity on the fixed support gives a success probability at least $\exp[-n(d_j+\xi)]$ per draw for small enough tolerances. Independence makes the probability of no success vanish.

The first successful candidate conditional on its joint type with sender and prefix is uniform within the corresponding conditional type class. Indeed, conditional on the incoming blocks and prefix and on the index under consideration, the event of all earlier draws failing is independent of this draw before testing it. In each sender-prefix cell the counts subdivided by the other block's symbols are therefore hypergeometric, with variances at most $n$. Their means divided by $n$ give the empirical conditional product within the cell. This is close to the target joint law by the input and candidate typicalities and $U_j\perp B_j\mid A_j,U_{<j}$. Indeed on each positive cell the empirical denominator is bounded away from zero for small tolerances, and zero cells are absent. Chebyshev's inequality over the finite cells now gives full joint typicality with probability tending to one. The strict tolerance margins absorb rounding and sampling fluctuations. The initial blocks are typical by the law of large numbers. The list reached at each step is fresh because the imagined choices use only earlier lists. Induction proves that the complete path and both blocks are jointly typical with probability tending to one, averaged over the design.

\subsection{Sending indices for testing}
Send the indices in full. Require both parties to report success and typicality of their own block with the complete path. Fix a design of vanishing null error by averaging. For a fixed path, the probability that an independent $P_X^n$ block passes its marginal typicality check is at most $\exp[-n(I(X;U)-\xi)]$, by the same type count, summing over the polynomially many types. The analogous $Y$ event is independent under the alternative. Even ignoring whether a path is actually chosen, there are at most $\exp[n(S_U+2m\xi+o(1))]$ paths. The union bound gives exponent at least
\[
 I(X;U)+I(Y;U)-S_U-(2m+2)\xi-o(1)
 =J-(2m+2)\xi-o(1).
\]
The rate is at most $S_U+2m\xi+o(1)$. Taking $\xi$ down to zero proves the testing assertion.

\subsection{Sending bin numbers for a key}
At each prefix independently assign each index to a uniform bin among $\lceil\exp(n(d_j-e_j+4\xi))\rceil$ choices. Send just the bin. The receiver looks for a unique candidate in it typical with its block and the prefix. Compare with the imagined path up to the first error. Its index choices ignore bins. Before inspecting the current list, the expected number of candidates typical with the receiver and prefix is at most
$\lceil\exp(n(d_j+2\xi))\rceil\exp[-n(e_j-\xi)]$
by conditional type counting. Given the list and imagined choice, each \emph{other} such candidate collides with probability the reciprocal of the number of bins. This bounds the error from competitors by $O(e^{-n\xi})$, without conditioning the list on which candidate won. In particular the unconditional count includes candidates preceding the winner. Conditioning first on their failure at the sender could bias their typicality at the receiver. The intended candidate passes on joint typicality. A union bound and averaging fix lists and bins with vanishing total failure probability.

On the event of joint typicality and correct decoding let $p_w$ be the unnormalized probability of complete index path $w$. Each path fixes $u^n$, so the joint type bound for $(X,Y)$ gives $p_w\le\exp[-n(S_U-\xi)]$. Its bin transcript $f(w)$ has at most $B=\exp[n(S_U-J+4m\xi+o(1))]$ possible values. Independently color each path uniformly in $[M]=\{1,\dots,M\}$. Write $p_f=\sum_{w:f(w)=f}p_w$ and $p_{kf}$ for the same sum restricted to color $k$. Independence, variance addition and Cauchy--Schwarz yield
\[
 \E\sum_{k,f}|p_{kf}-p_f/M|
 \le\sqrt{MB\sum_{k,f}\operatorname{Var}(p_{kf})}
 \le\sqrt{MB\sum_w p_w^2}
 \le\sqrt{MB\,e^{-n(S_U-\xi)}}.
\]
Choose $\log M/n$ approaching $J-(4m+2)\xi$ if positive, otherwise take $M=1$. Fix a coloring attaining at most the mean error. Restoring the failure mass changes the actual and ideal laws by at most that mass each in $\ell^1$. The two terminals use the colors of their respective paths. Sending bins costs the claimed directional rates as $\xi\downarrow0$. This proves Proposition~\ref{prop:local}. \hfill$\square$

\subsection{The reverse reduction at a prescribed horizon}\label{sec:horizon}
We record the ordinary weak converse for a pair, including the role of private randomness. It also gives a block version of the symmetric support inequality. At a fixed public history and given both blocks, the restrictions on the two private tapes factor into one event on each side. Thus the next sender, conditional on its own block and public past, has a local kernel. The conditional law of its tape given the blocks and history depends only on its block and that history. This argument also holds at a completed transcript and for a local output.

Let $T$ be any such complete interaction, $S$ its independent public seed, and $C_i=(S,X_{<i},Y_{>i})$. For coordinate $i$ the interaction with auxiliary $(C_i,T)$ is a mixture of legal one-copy lists of the same length. Indeed $C_i$ is independent of the pair, and one can draw $Y_{<i}$ privately at $Y$ given $X_{<i}$ and $X_{>i}$ privately at $X$ given $Y_{>i}$. The draws and tapes are independent across sides conditional on $C_i$. Combine the context with the first message if necessary. Denote the resulting one-copy quantities by $J_i,S_i,i_{X,i},i_{Y,i}$. Use $J^{(n)},S^{(n)},i_X^{(n)},i_Y^{(n)}$ for the block analogues given $S$.

For detail, in the next entropy calculation suppress common conditioning on $(S,T)$ and write $D_i=(X_{<i},Y_{>i})$. The two sums of marginal entropies $H(X_i\mid D_i)$ and $H(Y_i\mid D_i)$ equal the respective block entropies less the same quantity
\[
 \Gamma=\sum_i I(X_i;Y_{>i}\mid X_{<i})
       =\sum_i I(Y_i;X_{<i}\mid Y_{>i}).
\]
This follows by differencing $I(X_{\le i};Y_{>i})$ at successive cuts. Expanding first $X_i$ and then $Y_i$ gives
\begin{equation}\label{eq:crossentropy}
 \sum_i H(X_i,Y_i\mid D_i)
 =H(X^n,Y^n)-\Gamma+\sum_i I(Y_i;X_{>i}\mid X_{\le i},Y_{>i}).
\end{equation}
Each last term vanishes here. Conditional on $X_{\le i},Y_{>i},S,T$, the product input law times the two local transcript likelihoods factors between $X_{>i}$ and $Y_{\le i}$. Consequently
\begin{align}
 \sum_i S_i&=S^{(n)}+\Gamma,& \sum_i J_i&=J^{(n)}+\Gamma,\label{eq:common}\\
 \sum_i i_{X,i}&=i_X^{(n)},& \sum_i i_{Y,i}&=i_Y^{(n)}.\nonumber
\end{align}
This is the common correction of \cite[Lemma 7]{hadar}. In particular $J^{(n)}-\lambda S^{(n)}\le n V_\lambda$ for $0\le\lambda\le1$, with $V_\lambda$ defined in Section~\ref{sec:binary}. Arbitrary coarsening of the record need not preserve the factorization.

For the key converse one can first fix a seed with sum of conditional disagreement and conditional secrecy defect at most its mean, since the public seed is included in the secrecy test. This respects uniform hard budgets and fixes the schedule. Now let $T=(F,K)$, folding the last sender's key into its last slot for the auxiliary calculation. It is legal by the tape argument. Suppose this sender is $X$. Write $e$ for disagreement probability and $\delta$ for the secrecy defect of this key, at most the designated output's defect plus $e$. The receiver's tape and $K$ are conditionally independent given $Y^n,F,S$, so a deterministic estimator from those data has error at most $e$. Fano's inequality gives $H(K\mid Y^n,F,S)\le h(e)+e\log M$ for small $e$. A coupling with a uniform key at each public record gives $H(K\mid F,S)\ge(1-\delta)\log M-h(\delta)$ by the same entropy bound and concavity. Here $h$ denotes binary entropy in nats. By the local message identities,
\begin{align*}
 J^{(n)}&\ge I(K;Y^n\mid F,S)\ge (1-\delta-e)\log M-h(e)-h(\delta),\\
 i_X^{(n)}&\le b_X+h(e)+e\log M,\qquad i_Y^{(n)}\le b_Y.
\end{align*}
Since $J^{(n)}\le nI(X;Y)$, the error terms are $o(n)$ for vanishing defects. Interchange the roles for a last $Y$ sender. Equations~\eqref{eq:common} and averaging now give the closed auxiliary region, including at maximum key for any fixed positive alternating horizon. Convex mixtures at the same horizon can be implemented by concatenating the corresponding subblock messages in each slot. Independent public choice of a starting order only mixes the two lists when both are allowed. For growing horizons the same argument uses the closure of the union. Part II will strengthen the converse without using small error terms proportional to $\log M$.

\parttitle{Part I}{Evaluating a binary edge}
\section{Splitting a binary law}\label{sec:binary}

At fixed $P$, let $H(P)$ be the joint entropy, $I(P)$ the mutual information and
\[
 V_\lambda(P)=\sup_U (J-\lambda S_U),\qquad
 \omega_\lambda(P)=\lambda H(P)-I(P).
\]
Here $0\le\lambda\le1$ and the supremum ranges over the finite local auxiliaries of \eqref{eq:JS}. The key capacity under a total discussion rate $R$ is
\begin{equation}\label{eq:support}
 K_P(R)=\inf_{0\le\lambda<1}\frac{V_\lambda(P)+\lambda R}{1-\lambda}.
\end{equation}
Indeed $(1-\lambda)J-\lambda(i_X+i_Y)=J-\lambda S_U$. Extend the closed region downwards to negative key rates. By free disposal every direction with finite support has nonnegative key and nonpositive discussion coefficient. Normalizing the sum of their absolute values to one gives exactly $(1-\lambda,-\lambda)$. The case $\lambda=1$ enforces $R\ge0$ and $\lambda=0$ gives the key ceiling $I(P)$. Separation proves \eqref{eq:support} including $R=0$. Solving the same inequalities for $R$ at a fixed feasible key $t$ and adding $t$ yields the dual cost formula. In particular, for use in Section~\ref{sec:main},
\begin{equation}\label{eq:dualcost}
 s(t)=\sup_{0<\lambda\le1}\frac{t-V_\lambda(P)}{\lambda},\qquad 0\le t\le I(P).
\end{equation}
Thus no choice of a number of messages enters the final optimization if the supports can be evaluated.

For a positive table on signs, expand its log density in $1,x,y,xy$ and take hyperbolic tangents of the three nonconstant coefficients. Up to relabeling, the result is
\[
 P_\rho^{a,b}(x,y)=
 \frac{(1+ax)(1+by)(1+\rho xy)}{4Z(a,b)},\qquad Z(a,b)=1+\rho ab ,
\]
where $0\le\rho<1$ and $|a|,|b|<1$. In particular $\atanh\rho$ is one quarter of the log odds ratio after relabeling. Independent observations give zero key and zero testing exponent. Henceforth $0<\rho<1$.

A message from the $X$ terminal splits $a$ at fixed $b$. More precisely, for $a=\sum_j\alpha_j a_j$ with convex weights, set
\begin{equation}\label{eq:split}
 P(j\mid x)=\alpha_j\frac{1+a_jx}{1+ax},\qquad
 P(j)=\alpha_j\frac{Z(a_j,b)}{Z(a,b)} .
\end{equation}
The posterior is $P_\rho^{a_j,b}$. Conversely any nonnegative function of a sign is a constant times $1+a_jx$ with $|a_j|\le1$, so every posterior split is of this form after removing null branches. At a deterministic input all positive branches keep that coordinate fixed. If the other coordinate is deterministic the displayed rule still applies to a nondeterministic sender. Apply the symmetric construction at $Y$. The distinction between the two probability vectors in \eqref{eq:split} matters throughout this part.

Let $\Psi_\rho(a,b)=Z(a,b)\omega_\lambda(P_\rho^{a,b})$ and $F_\lambda$ be its least separately concave majorant on the closed square. Repeated splitting gives
\begin{equation}\label{eq:envelope}
 V_\lambda(P_\rho^{a,b})=
 \frac{F_\lambda(a,b)}{Z(a,b)}-\omega_\lambda(P_\rho^{a,b}).
\end{equation}
In fact the support difference is the expected terminal $\omega_\lambda$ minus its initial value. In a tree let $\alpha(w)$ be the product of the coordinate weights on the path to leaf $w$. Its actual probability is $\alpha(w)Z(w)/Z(a,b)$ by telescoping, where $Z(w)$ is evaluated at its final tilt. Thus $Z(a,b)$ times expected payoff is $\sum_w\alpha(w)\Psi_\rho(w)$. A bounded tree with speaker chosen from the public prefix embeds into a fixed alternating list by inserting constant slots. The supremum of finite-tree payoffs is separately concave by grafting near optimizers, and Jensen's inequality bounds it by every majorant. This is the LCV entropy envelope in explicit coordinates.

\section{The symmetric support plane}\label{sec:plane}

Write $h(x)=-x\log x-(1-x)\log(1-x)$ with the continuous conventions, and $\iota(t)=\log 2-h((1+t)/2)$. At the origin the source has fair marginals. Here a single auxiliary message achieves the whole total-rate boundary. We prove the stronger pointwise inequality proposed in \cite[Appendix F]{lcv}. The subsequent construction for biased sources gives another way to evaluate the support at the origin.

\begin{theorem}[Four contacts]\label{th:plane}
For $0<a_0<1$ put
\[
 \lambda=\frac{\rho\atanh(\rho a_0)}{\atanh a_0},\quad
 V=\frac{\atanh(\rho a_0)}{a_0},\quad
 \gamma=V-(1+\lambda)\atanh\rho .
\]
On the entire tilt square,
\begin{equation}\label{eq:plane}
 \omega_\lambda(P_\rho^{a,b})-\gamma\left(\frac{\rho+ab}{1+\rho ab}-\rho\right)
 \le \omega_\lambda(P_\rho^{a_0,0}).
\end{equation}
Equality holds exactly at $(\pm a_0,0),(0,\pm a_0)$. For $0\le z\le1$, the symmetric capacity curve is
\[
 R=\iota(z)-\iota(\rho z),\qquad K=\iota(\rho z).
\]
For larger $R$, $K$ stays at $\iota(\rho)$.
\end{theorem}

\paragraph{Translation of the conjecture.}
With $\epsilon=(1-\rho)/2$, $\alpha=(1-a_0)/2$, $f=(1-a)/2$, $g=(1-b)/2$, the slope $s$ in \cite[(325)]{lcv} is $\lambda$. In nats their coefficient $c$ in (327) satisfies
\[
 \frac{c}{8\epsilon(1-\epsilon)}
 =\frac{1}{2a_0}\log\frac{1+\rho a_0}{1-\rho a_0}
 -\frac{1+\lambda}{2}\log\frac{1+\rho}{1-\rho}=\gamma .
\]
Indeed the crossover convolution of $\epsilon,\alpha$ equals $(1-\rho a_0)/2$. Also $f*\bar g*\epsilon=Z/2$ in their notation. Hence the correction in (328) is $\gamma(1-\rho^2)ab/Z=\gamma(\E XY-\rho)$, exactly \eqref{eq:plane}. The axis law has joint entropy $h(\epsilon)+h(\alpha)$ and mutual information $h((1-\rho a_0)/2)-h(\epsilon)$. A sign flip covers negative correlation, and simultaneous reversal of both contact signs handles $\alpha>1/2$.

\subsection{Stationarity in the two fields}
Denote the left side of \eqref{eq:plane} by $\Omega$. On $b=0$ its derivative in $a$ is $\rho\atanh(\rho a)-\lambda\atanh a$. The ratio defining $\lambda$ decreases strictly from $\rho^2$ to zero. Indeed the power series quotient is a weighted average of $\rho^{2j+2}$ with weights $a^{2j}/(2j+1)$, shifting strictly toward larger $j$ as $a>0$ increases. In general for weights $w_j z^{d_j}$ with positive $w_j$ and increasing $d_j$, differentiating the weighted mean of $b_j$ in $\log z$ gives the weighted covariance of $b_j,d_j$. Its sign for monotone $b_j$ follows by averaging $(b_j-b_k)(d_j-d_k)/2$ over two independent indices. All power series used this way converge absolutely with their derivatives in the open interval. This establishes the four axis maxima and excludes the origin. On an outer edge with one nondeterministic sign, giving the missing sign mass $\epsilon$ changes joint entropy by $h(\epsilon)+O(\epsilon)$, mutual information and correlation by $O(\epsilon)$. The conditional channel remains fixed and the other marginal has full support. At a corner keep one sign deterministic and vary the other. Both perturbations strictly increase $\Omega$ for small $\epsilon$.

Use the fields $(\atanh a,\atanh b)$ and let $\Sigma$ be the covariance of $(X,Y)$. It is positive definite in the interior. The gradient of $\Omega$ in these fields is $\Sigma$ times the vector
\begin{equation}\label{eq:stat}
 \binom{\atanh(\rho b)-\lambda\atanh a}{\atanh(\rho a)-\lambda\atanh b}
 -\frac V{1-\rho ab}\binom{b-\rho a}{a-\rho b}.
\end{equation}
Indeed the marginal fields are $\atanh a+\atanh(\rho b)$ and its swap. Differentiate $(1+\lambda)H(X,Y)-H(X)-H(Y)$ using the covariance identity for derivatives in exponential families. The coefficient of the covariance with $XY$ becomes $-(1+\lambda)\atanh\rho-\gamma=-V$. Explicitly, $\E X=(a+\rho b)/Z$ and $\E Y=(b+\rho a)/Z$. With $Z=1+\rho ab$ this gives
\[
 \Sigma=\frac{1}{Z^2}
 \begin{pmatrix}
 (1-a^2)(1-\rho^2 b^2)&\rho(1-a^2)(1-b^2)\\
 \rho(1-a^2)(1-b^2)&(1-b^2)(1-\rho^2 a^2)
 \end{pmatrix}.
\]
Multiplying $(b-\rho a,a-\rho b)^{\mathsf T}$ by $\Sigma/(1-\rho ab)$ yields $(1-\rho^2)(b(1-a^2),a(1-b^2))^{\mathsf T}/Z^2$, the required covariance with $XY$. In particular the four proposed contacts are stationary.

\subsection{A reciprocal curve}
Set $T(z)=\atanh(z)/z$, $T(0)=1$, $L(z)=T(\rho z)$, $A(z)=(1-z^2)T(z)$ and
$u(z)=1/L(z),\,v(z)=1/T(z)$ for $0\le z<1$.
We will use two facts. First, $A$ decreases strictly, since
\[
 1-A(z)=\sum_{j\ge1}\frac{2z^{2j}}{(2j-1)(2j+1)} .
\]
Second, $v$ as a function of $u$ is strictly concave with slope greater than $1/\rho^2$ in the interior. To see this, write $1/T(\sqrt s)=1-\sum_{j\ge1}c_js^j$. All $c_j$ are positive by the reciprocal sign criterion of Kaluza \cite{kal,kaluza}. Indeed $t_j=1/(2j+1)$ has increasing successive ratios. Starting at $c_1=t_1$, the recursion $t_n=\sum_{j=1}^n c_jt_{n-j}$ gives
$\sum_{j<n,\,j\ge1}c_jt_{n-j}<(t_n/t_{n-1})t_{n-1}$. Summing this recursion with weights $s^n$ by nonnegativity gives $T(\sqrt{s})\sum_{j\ge1}c_js^j=T(\sqrt{s})-1$ for $0\le s<1$. Now $v'(z)/u'(z)$ is a weighted mean of $\rho^{-2j}$ with weights $2jc_j\rho^{2j}z^{2j-1}$, increasing strictly in $z$ while $u$ decreases. Since $zT'/T=(1-A)/A$, $A(z)<A(\rho z)$ and $1-A(\rho z)<\rho^2(1-A(z))$ by the series above, we also have
\begin{equation}\label{eq:lograt}
 \frac{L'/L}{T'/T}=\frac{A(z)(1-A(\rho z))}{A(\rho z)(1-A(z))}<\rho^2 .
\end{equation}
The ratio $L'/T'$ decreases strictly by the same weighted-mean argument applied to the positive series for $T'$.

\subsection{Excluding unequal nonzero biases}
Take $a=p,\ b=\sigma q$ with $0<q<p<1$, $\sigma=\pm1$, using the symmetries. Put $D=1-\sigma\rho pq$, $C=p^2L(p)T(p)-q^2L(q)T(q)>0$,
\[
 \alpha=\rho pq[A(q)-A(p)],\quad
 \beta=Dq^2T(q)\frac{L(p)-L(q)}{L(p)},\quad
 \xi=\frac{A(\rho q)-A(\rho p)}{\rho^2[A(q)-A(p)]}.
\]
Thus $0<\xi<1$. Write $k=(v(q)-v(p))/(u(q)-u(p))>1$. Divide \eqref{eq:stat} by $V$ and use $\lambda/V=\rho/T(a_0)$. Since $V=\rho L(a_0)$ the equations at stationarity, writing $u_0=u(a_0)$ and $v_0=v(a_0)$, are
\begin{align*}
 \sigma q L(q)u_0-\rho p T(p)v_0&=(\sigma q-\rho p)/D,\\
 p L(p)u_0-\sigma\rho q T(q)v_0&=(p-\sigma\rho q)/D.
\end{align*}
The determinant is $\rho C$. Elimination gives
\begin{align*}
 DCu_0&=p^2T(p)-q^2T(q)-\sigma\rho pq[T(p)-T(q)],\\
 DCv_0&=p^2L(p)-q^2L(q)-\sigma(pq/\rho)[L(p)-L(q)].
\end{align*}
Subtracting the values at $p$ and using
$k=L(p)L(q)[T(p)-T(q)]/(T(p)T(q)[L(p)-L(q)])$ gives
\begin{align*}
 DC[u(a_0)-u(p)]&=\sigma\alpha-\beta,\\
 DC[v(a_0)-v(p)]&=\sigma\xi\alpha-k\beta .
\end{align*}
For $\sigma=-1$ the point at $a_0$ lies to the left of $u(p)$, yet the proposed secant slope $(\xi\alpha+k\beta)/(\alpha+\beta)$ is less than $k$. Strict concavity requires a slope larger than that of the chord from $u(p)$ to $u(q)$.

For $\sigma=1$ we need $\beta<\alpha$. The inequality $T(\rho z)\ge1$ gives $L'/L\le\rho^2z/(1-\rho^2z^2)$. Integration yields $L(q)/L(p)\ge\sqrt{(1-\rho^2p^2)/(1-\rho^2q^2)}$. Also $-A'(z)-zT(z)=(T(z)-1)/z>0$, so $A(q)-A(p)>T(q)(p^2-q^2)/2$. Rationalizing the square root gives
\[
 1-\frac{L(q)}{L(p)}\le
 \frac{\rho^2(p^2-q^2)}
 {1-\rho^2q^2+\sqrt{(1-\rho^2q^2)(1-\rho^2p^2)}} .
\]
Inserting both bounds in $\beta/\alpha$ reduces the desired inequality to
\[
 2\rho(1-\rho pq)q/p\le 1-\rho^2q^2+\sqrt{(1-\rho^2q^2)(1-\rho^2p^2)}.
\]
Set $x=\rho p,y=\rho q$. Increasing $\rho$ to one in $2(\rho-xy)y/x$ only enlarges the left side. The difference after this enlargement is
$\sqrt{1-y^2}\sqrt{1-x^2}+1+y^2-2y/x$, concave in $x\in[y,1]$ with nonnegative endpoints. Hence $u(a_0)>u(p)$ but the secant slope is $(\xi\alpha-k\beta)/(\alpha-\beta)<1$, again impossible.

\subsection{The two diagonals}
At $a=z,b=\sigma z$, $0<z<1$, let $D=1-\sigma\rho z^2$ and $P_z=1-\rho^2z^2$. At a stationary point the field Hessian equals $\Sigma$ times the Jacobian of \eqref{eq:stat}. Both matrices have equal diagonals and equal off-diagonals. The latter matrix has entries $-\lambda+V\rho(1-z^2)^2/D^2$ on the diagonal and $(1-z^2)(\rho/P_z-VP_z/D^2)$ off it. Thus in direction $(1,-\sigma)$ the sign is that of
\begin{equation}\label{eq:hess}
 -\lambda-\sigma\rho(1-z^2)/P_z+V(\rho+\sigma)(1-z^2)/D.
\end{equation}
For $\sigma=1$ stationarity says $L(z)/L(a_0)-\rho T(z)/T(a_0)=(1-\rho)/D$. At $z=a_0$ the left side is smaller. For $z\ge a_0$ it decreases by \eqref{eq:lograt} and monotonicity of $L'/T'$, while the right side increases. Therefore $z<a_0$. Substitute $\lambda=\rho L(z)/T(z)-V(1-\rho)/(DT(z))$ in \eqref{eq:hess}. The expression increases in $V$, and even at $V_z=\rho L(z)<V$ it is
\[
 (1-z^2)\{V_z[1+\rho-\rho/T(z)]/D-\rho/P_z\}>0 .
\]

Indeed $V_z\ge\rho$, $T(z)\ge1$ and $D<P_z$.

For $\sigma=-1$, put $x=L(z)/L(a_0)$, $y=T(z)/T(a_0)$. Now $x+\rho y=(1+\rho)/D$, which again implies $z<a_0$. Write $A=A(z)$, $B=A(\rho z)$, $K=A(1-B)/(B(1-A))$. By the secant bound of the reciprocal curve,
\[
 \frac{1-x}{1-y}=\frac{v(z)}{u(z)}
 \frac{u(z)-u(a_0)}{v(z)-v(a_0)}\le K.
\]
Here the secant slope of $v$ against $u$ from $u(a_0)$ to $u(z)$ is at least the derivative at the right endpoint. Multiplying its reciprocal by $v(z)/u(z)$ gives the bound \eqref{eq:lograt}. Thus for $d=1-y$ and $C_z=(1+\rho)\rho z^2/D$, $1-x=C_z-\rho d$ and $d\ge C_z/(K+\rho)$. Divide \eqref{eq:hess} by $V(1-z^2)$ to obtain $x/B-\rho y/A-(1-\rho)/D$, increasing in $d$. Indeed the coefficient of $d$ is $\rho/B+\rho/A$. At the lower bound on $d$, multiplication by $DAB(K+\rho)$ gives, with $w=z^2$,
\begin{align*}
 &D(A-\rho B)(K+\rho)-(1-\rho)AB(K+\rho)\\
 &\qquad +(1+\rho)\rho w(\rho B-AK)\\
 &\quad=\frac{-A^2(1-B)^2+\rho^2[B^2(1-A)^2-w(B^2-A^2)]}{B(A-1)} .
\end{align*}
The numerator is negative. Indeed, set $w=z^2$, $X(t)=1/A(\sqrt t)-1$ and $G(t)=(1-t)X(t)^2-2tX(t)$. After division by $A^2B^2$ the numerator equals $\rho^2G(w)-G(\rho^2w)$. Since $(1-t)X(t)/t=1-\sum_{j\ge1}c_jt^{j-1}$ by the reciprocal series, $G(t)/t=-X(t)[1+\sum_{j\ge1}c_jt^{j-1}]$ is strictly decreasing. Both positive factors increase, the first strictly. The denominator is negative as well. Hence both diagonal types have a direction of positive curvature and cannot maximize.

\subsection{From the plane to the curve}
This exhausts possible maxima of $\Omega$ and proves \eqref{eq:plane}. The correlation term in parentheses has mean zero over every posterior tree started at the symmetric source. Averaging the inequality gives
$J-\lambda S_U\le\iota(\rho a_0)-\lambda\iota(a_0)$. A single split to $(\pm a_0,0)$ attains equality, with $S_U=\iota(a_0)$ and $J=\iota(\rho a_0)$. In view of \eqref{eq:common}, the same bound multiplied by $n$ holds for the full block information difference $J^{(n)}-\lambda S^{(n)}$. At discussion rate $R=\iota(a_0)-\iota(\rho a_0)$ the key upper bound follows by dividing by $1-\lambda>0$ in \eqref{eq:support}. These rates $R$ increase continuously from zero to $h((1-\rho)/2)$ since the derivative is $\atanh a_0-\rho\atanh(\rho a_0)>0$. Monotonicity gives zero capacity at zero cost by taking $a_0\downarrow0$. The maximum key is $I(X;Y)$, attained at the upper endpoint. This proves Theorem~\ref{th:plane} and recovers the endpoint of Tyagi \cite{tyagi}. For the plane itself, $a_0\downarrow0$ gives $\lambda=\rho^2,V=\rho$ by continuity. At $a_0=1$, $\lambda=\gamma=0$, and equality holds on all deterministic-variable edges. For $\rho=0$ the tilted laws are independent and the plane holds with zero coefficients. At $|\rho|=1$ the fair signs give a full bit of key without communication. The affine correction and proposed contacts are due to LCV. The calculation here establishes their global optimality.

\section{The biased binary envelope}\label{sec:biased}

The symmetric argument determines one support value at the center. A network with biased edge observations needs the value at its actual tilt. We construct an entire separately concave surface, taking care to join opposite signs at the axes. In this section $u=\max(|a|,|b|)$, $v=\min(|a|,|b|)$ and $r=\rho\,\operatorname{sign}(ab)$ off the axes. Write $\Psi=\Psi_r$ in these coordinates. An axis value uses either sign.

\begin{theorem}[Signed contact curves]\label{th:ode}
For $\lambda=0$, $F_\lambda=0$. For $\lambda\ge\rho^2$, $F_\lambda=\Psi_\rho$. Otherwise let $a_0\in(0,1)$ solve $\rho\atanh(\rho a_0)=\lambda\atanh a_0$. Only the axis calculation in Section~\ref{sec:plane} is needed here. For each sign $r$ solve
\begin{equation}\label{eq:ode}
 (c-v)\Psi_{uu}(c,v)c'
 =\Psi_v(c,v)-\Psi_u(c,v)-(c-v)\Psi_{uv}(c,v),\qquad c(0)=a_0 .
\end{equation}
There is a unique solution while $v<c(v)<1$, and it can be continued up to the diagonal or to $v=1$. At a first collision with the diagonal set $c(v)=v$ from then on, and set $c(1)=1$. Then
\begin{equation}\label{eq:formula}
 F_\lambda(a,b)=
 \begin{cases}
 \Psi(c(v),v)+(u-c(v))\Psi_u(c(v),v),&v\le u<c(v),\\
 \Psi(u,v),&u\ge c(v).
 \end{cases}
\end{equation}
Together with \eqref{eq:support} and \eqref{eq:envelope}, this evaluates every full-support binary total-rate curve.
\end{theorem}

Figure~\ref{fig:boundary} illustrates the two sign choices and the splitting argument used to establish attainability. The stopping boundary is a function of the smaller absolute tilt. It need not be decreasing from its initial contact.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[yshift=-7.15cm,x=9cm,y=13cm]
 \foreach \t in {0.6,0.7,0.8}{
  \draw[ink!18] (0,\t)--(.69,\t);
  \node[left] at (0,\t) {$\t$};}
 \foreach \t in {0,0.2,0.4,0.6}{
  \draw[ink!25] (\t,.55)--(\t,.87);
  \node[below] at (\t,.55) {$\t$};}
 \draw[ink,->] (0,.55)--(.71,.55) node[below] {$v$};
 \draw[ink,->] (0,.55)--(0,.89) node[above] {$c_r(v)$};
 \draw[ink] (-.008,.83)--(.008,.83);
 \node[anchor=east,font=\scriptsize,ink] at (-.012,.838){$a_0$};
 \draw[densely dotted,ink] (.55,.55)--(.69,.69);
 \draw[sea,very thick] plot[smooth] coordinates {
 (0,.83)(.05,.8313)(.10,.8312)(.15,.8297)(.20,.8267)
 (.25,.8219)(.30,.8152)(.35,.8060)(.40,.7938)(.45,.7776)
 (.50,.7563)(.55,.7283)(.60,.6920)(.6482,.6482)};
 \draw[rust,thick,dashed] plot[smooth] coordinates {
 (0,.83)(.05,.8274)(.10,.8234)(.15,.8179)(.20,.8107)
 (.25,.8016)(.30,.7902)(.35,.7760)(.40,.7583)(.45,.7361)
 (.50,.7081)(.55,.6731)(.60,.6298)(.6151,.6151)};
 \fill[sea] (.6482,.6482) circle(1.7pt);
 \fill[rust] (.6151,.6151) circle(1.7pt);
 \node[sea] at (.43,.831){$r=+\rho$};
 \node[rust] at (.30,.746){$r=-\rho$};
 \node[ink] at (.36,.577){$u=v$};
 \draw[ink,->] (.425,.577)--(.574,.577);
\end{scope}
\begin{scope}[xshift=8.55cm,x=6.1cm,y=5.35cm]
 \draw[ink,->] (0,0)--(.93,0) node[right] {$a$};
 \draw[ink,->] (0,0)--(0,.9) node[above] {$b$};
 \foreach \pos in {.2,.5,.8}{
  \draw[ink] (\pos,0)--(\pos,-.014) node[below,font=\scriptsize] {$\pos$};
  \draw[ink] (0,\pos)--(-.014,\pos) node[left,font=\scriptsize] {$\pos$};}
 \draw[ink!70,densely dotted] (0,0)--(.83,.83);
 \draw[sea,thick] plot[smooth] coordinates {
 (0,.83)(.10,.8312)(.20,.8267)(.30,.8152)(.40,.7938)(.50,.7563)
 (.55,.7283)(.60,.6920)(.6482,.6482)(.6920,.60)(.7283,.55)
 (.7563,.50)(.7938,.40)(.8152,.30)(.8267,.20)(.8312,.10)(.83,0)};
 \foreach \t/\lo/\hi/\endpt in {.50/.40/.7563/.7938,.40/.30/.7938/.8152,.30/.20/.8152/.8267}{
  \draw[sea,->] (\t,\t)--(\hi,\t);
  \draw[sea,->] (\lo,\t)--(\lo,\endpt);
  \draw[very thick,rust,-{Stealth[length=1.5mm]}] (\t,\t)--(\lo,\t);
  \draw[very thick,rust,-{Stealth[length=1.5mm]}] (\lo,\t)--(\lo,\lo);
  \fill[ink] (\t,\t) circle(1.4pt);}
 \node[ink,anchor=west,fill=white,inner sep=1pt,font=\scriptsize] at (.72,.68){$(.5,.5)$};
 \draw[ink!70,thin,->] (.745,.65)--(.516,.514);
 \node[rust] at (.59,.11){continue};
 \node[sea] at (.60,.846){stop};
 \draw[rust,->] (.41,.11)--(.21,.205);
\end{scope}
\end{tikzpicture}
\caption{Left, the live solutions of \eqref{eq:ode} for $\rho=0.85$, $a_0=0.83$ and $\lambda\simeq0.62825$, shown up to diagonal contact. Right, three moves in the positive quadrant starting at $(0.5,0.5)$. Each split has a stopping branch (teal) and a continuing branch (rust). The plotted values are numerical illustrations.}
\label{fig:boundary}
\end{figure}

\subsection{Curvature and the obstacle}
Put $G(t)=(1-t^2)(1-\rho^2t^2)$, $Z=1+ruv$ and
\[
 W(u,v)=\lambda\frac{1-\rho^2v^2}{(1-u^2)Z}
 -\frac{\rho^2(1-v^2)}{(1-\rho^2u^2)Z},\qquad
 R_*(u,v)=\rho^2\frac{(1-u^2)(1-v^2)}{(1-\rho^2u^2)(1-\rho^2v^2)} .
\]
For affine unnormalized weights $w$ of sum $Z$, the second derivative of their entropy perspective $-\sum w\log w+Z\log Z$ is $-\sum(w')^2/w+(Z')^2/Z$. Apply this to the joint law and its two marginals. The two marginal weights at sign $x$ or $y$ respectively are
\[
 w_X(x)=(1+ux)(1+rvx)/2,\qquad w_Y(y)=(1+vy)(1+ruy)/2 .
\]
Thus the marginal second derivatives are the negatives of the first and second positive fractions defining $W$, respectively, with the factor $\lambda$ removed from the first. The joint second derivative equals that of the $X$ marginal because the conditional law of $Y$ given $X$ is constant in $u$, so its scaled conditional entropy is affine. In $(1+\lambda)ZH(X,Y)-ZH(X)-ZH(Y)$ this yields
\[
 \Psi_{uu}=-W=\frac{N}{ZG(u)},\quad
 \Psi_{vv}=-W\frac{G(u)}{G(v)},\quad
 N=(R_*-\lambda)(1-\rho^2u^2)(1-\rho^2v^2).
\]
Hence $W$ changes sign at most once from negative to positive as $u$ increases. The case $\lambda\ge\rho^2$ follows. For $\lambda=0$, revelation of either sign attains the upper bound zero on terminal payoff.

For the remaining slopes let
\[
 J_0(u,v)=\int_v^u [W(t,v)+(t-v)W_v(t,v)]\dd t.
\]
This equals the right side of \eqref{eq:ode} by differentiation in $u$ and symmetry on the diagonal. For evaluation one may also use
\begin{align*}
 J_0(u,v)&=(1-r)\{\lambda(\atanh u-\atanh v)+\atanh(ru)-\atanh(rv)\}\\
 &\qquad-r(1-\lambda)(u-v)/(1+ruv).
\end{align*}
Indeed its $u$ derivative is $(1-r)[\lambda/(1-u^2)+r/(1-r^2u^2)]-r(1-\lambda)(1+rv^2)/Z^2$, equal to $W+(u-v)W_v$ after collecting terms, and its diagonal value vanishes. Thus $c'=-J_0(c,v)/[(c-v)W(c,v)]$. Write
\[
 q(v)=\Psi_u(c(v),v),\qquad D(v)=\Psi(c(v),v)-(c(v)-v)q(v).
\]
The two derivatives on the diagonal of the proposed tangent patch must agree. In fact \eqref{eq:ode} gives exactly
\begin{align}
 q'&=(\Psi_v-\Psi_u)/(c-v),\quad D'=2q,\nonumber\\
 (c-v)q''&=-W(c,v)\{G(c)/G(v)-(c')^2\}.\label{eq:qprime}
\end{align}
The last equality follows by differentiating the first and substituting $q'=\Psi_{uv}+\Psi_{uu}c'$.

The gap $D(v)-\Psi(v,v)$ equals $\int_v^c(t-v)W(t,v)\dd t$ and has derivative $-2\int_v^c W(t,v)\dd t$. At $v=0$ the unweighted integral vanishes by axis stationarity. Thus the initial gap and $W(a_0,0)$ are strictly positive, and the differential equation starts analytically. At a vanishing gap with $c>v$, $W$ would have to change sign at some $t_0\in(v,c)$. Subtracting $(t_0-v)\int_v^c W$ from the zero weighted integral gives $\int_v^c(t-t_0)W(t,v)\dd t>0$. Thus the unweighted integral would be negative and the gap derivative positive. This excludes a first such zero. In particular $W(c,v)>0$ persists. For fixed $v$ the difference between tangent and obstacle at $u\le c$ is $\int_u^c(t-u)W(t,v)\dd t$. It is positive for $u<c$ in the outer positive-curvature-weight segment, and concave in $u$ on the remaining segment with positive endpoint values. This proves strict majorization throughout the open tangent region.

\subsection{A directional inequality}
It remains to show $|z|\le1$ for $z=c'\sqrt{G(v)/G(c)}$. We first derive a barrier independent of the choice of sign. Where $u>v\ge0$ and $W>0$, put
\[
 k=\log\frac{-N}{Z[G(u)G(v)]^{1/4}},\quad
 M_u=\sqrt{G(u)}\,k_u,\quad M_v=\sqrt{G(v)}\,k_v .
\]
We claim $M_u>|M_v|$. Set $b(t)=t/\sqrt{G(t)}$, $B=(1-u^2)(1-v^2)$,
$D_0=1-\rho^2u^2v^2$, $A=D_0-B$ and
\[
 C_0=\frac{2(1-\rho^2)R_*}{\lambda-R_*}+\frac{1-3\rho^2}{2}.
\]
Logarithmic differentiation gives $M_u=b(u)(C_0+\rho^2u^2)-rv\sqrt{G(u)}/Z$ and its swap. Consequently
\begin{equation}\label{eq:barrier}
 M_u\pm M_v=(b(u)\pm b(v))
 \left(C_0+\frac{\rho^2A\mp r\sqrt{G(u)G(v)}}{D_0}\right).
\end{equation}
To verify the factorization, the differences of $b^2$ and $t^2 b^2$ between $u$ and $v$ equal $(u^2-v^2)/[G(u)G(v)]$ times $D_0$ and $A$, respectively. Multiplying numerator and denominator by $b(u)\mp b(v)$ now gives
\[
 \frac{u^2 b(u)\pm v^2 b(v)}{b(u)\pm b(v)}
 =\frac{A\mp uv\sqrt{G(u)G(v)}}{D_0}.
\]
The two terms from differentiating $-\log Z$, divided by $b(u)\pm b(v)$, give $\mp r\sqrt{G(u)G(v)}/Z$. Combine them using $\rho^2uv/D_0+r/Z=r/D_0$.

Write $P_0=(1-\rho^2u^2)(1-\rho^2v^2)$. Then $P_0-B=(1-\rho^2)A$ and $R_*=\rho^2B/P_0$. Since $R_*<\lambda\le\rho^2$, $C_0\ge2B/A+(1-3\rho^2)/2$. With $x=B/D_0\in(0,1)$, either bracket in \eqref{eq:barrier} is bounded below by
\[
 \frac{2x}{1-x}+\frac{1-\rho^2}{2}-\rho^2 x
 -\rho\sqrt{x(1-\rho^2+\rho^2x)}
 \ \ge\ \frac{2x}{1-x}-2\rho^2x>0 .
\]
Here $P_0=(1-\rho^2)D_0+\rho^2B$, and the last comparison uses the geometric mean of $\rho^2x$ and $1-\rho^2+\rho^2x$. The first factors are positive because $b$ increases.

At either $z=\pm1$ we have $q''=0$ by \eqref{eq:qprime}. Put $p=c'$ and $g=\Psi_{uu}$. Differentiate $q'=\Psi_{uv}+gp$ and use $\Psi_{uvv}=\partial_u(gG(u)/G(v))$ at $u=c$. Since $p^2=G(c)/G(v)$ this gives
\[
 0=2g_up^2+2g_vp+gG'(c)/G(v)+gp'.
\]
In differentiating $z$ the additional term beyond $p'\sqrt{G(v)/G(c)}$ is $z[(\log G)'(v)-p(\log G)'(c)]/2$. Substituting $\log|g|=k-\frac34\log G(c)+\frac14\log G(v)$ gives
\begin{equation}\label{eq:zdot}
 z'=-2z(zM_u+M_v)/\sqrt{G(v)}<0\qquad(z=\pm1).
\end{equation}
The sign at the lower barrier points outwards. We must exclude an excursion below it by a separate argument.

\subsection{How a trajectory can end}
If $z<-1$ anywhere it remains below $-1$ by \eqref{eq:zdot}. Then $c$ decreases to a limit at a finite right endpoint $v_*<1$. An interior limit $c_*>v_*$ would have positive $W$ by the nonnegative gap and the sign change. Local continuation would be possible. Hence $c_*=v_*$ and $W(v_*,v_*)\ge0$.

\paragraph{Regular collision.}
If $W(v_*,v_*)>0$, write $d=c-v$ and $L=\log G$. With coefficients on the diagonal, integration and division of Taylor series give
\[
 \frac{J_0(c,v)}{dW(c,v)}
 =1+\frac{W_v-W_u}{2W}d+
 \left(\frac{W_{uv}-W_{uu}}{3W}
 +\frac{W_u(W_u-W_v)}{2W^2}\right)d^2+O(d^3).
\]
For example the numerator after division by $d$ has coefficients $W$, $(W_u+W_v)/2$ and $(W_{uu}/2+W_{uv})/3$. Here $W=e^kG(u)^{-3/4}G(v)^{1/4}$ with symmetric $k$. Thus $(W_v-W_u)/W=L'$ on the diagonal. The normalizing divisor $\sqrt{G(c)/G(v)}$ has the same linear term $L'd/2$ and quadratic term $(L''/4+(L')^2/8)d^2$. As $z$ is minus the ratio of the two series, the linear term cancels. Substitution of $(\log W)_u=k_u-3L'/4$ and $(\log W)_v=k_v+L'/4$ on the diagonal gives
\[
 z+1=d^2\left[\frac{k_{uu}-k_{uv}}3+\frac{k_u L'}6\right]_{\rm diag}
 +O(d^3).
\]
The bracket equals $\partial_u(M_u-M_v)/(3\sqrt{G(v)})$ there, strictly positive by \eqref{eq:barrier} since $b'>0$ and the lower bound on the bracket persists at the positive diagonal. This contradicts the excursion.

\paragraph{Singular collision.}
If $W(v_*,v_*)=0$ then $v_*>0$ and $W_u=W_v=\alpha>0$ there by the symmetric numerator. Put $\delta=v_*-v$. Uniformly for $0\le x\le d$,
\[
 W(v+x,v)=\alpha(x-2\delta)+O((d+\delta)^2),\qquad
 W_v(v+x,v)=\alpha+O(d+\delta).
\]
The gap inequality reads
\[
 0\le\alpha(d^3/3-\delta d^2)+O(d^2(d+\delta)^2).
\]
Hence $\delta\le d/3+O((d+\delta)^2)$, first implying $\delta=O(d)$ and then $\delta/d\le1/3+O(d)$. Both $J_0(c,v)$ and $dW(c,v)$ equal $\alpha(d^2-2\delta d)+O(d^3)$, with a leading term bounded below by a positive multiple of $d^2$. Thus $c'\to-1$, forcing $d/\delta\to2$ by integration. This contradicts the gap estimate. This argument excludes a singular collision for any trajectory.

\paragraph{Pairing the two signs.}
There is no excursion below $-1$ for either sign. Equality at zero would immediately force an excursion. At the axis $W_r(t,0)$ is sign-independent and $W_{r,v}(t,0)=-rtW_r(t,0)$. Hence $J_0(a_0,0)=-r\int_0^{a_0}t^2W_r(t,0)\dd t$. The weighted integral is strictly positive by the single crossing and zero unweighted integral. The two initial normalized slopes are opposite, with $c'_{+\rho}(0)>0$. Both therefore lie strictly between the barriers. Equation~\eqref{eq:zdot} and the exclusion just proved give $|z|<1$ throughout the live segment.

In particular $|c'|\le1$. At a finite endpoint below one the curve has a limit. To exclude $c=1$ at such an endpoint, use $1-\rho\le Z\le1+\rho$ in the explicit expression for $W$ to get
\[
 W(c,v)\ge \frac{\lambda(1-\rho^2)}{2(1+\rho)(1-c)}
                -\frac{\rho^2}{(1-\rho^2)(1-\rho)}.
\]
The formula for $J_0$ in terms of inverse hyperbolic tangents gives
$|J_0(c,v)|\le C_{\rho,\lambda,v_*}(1+|\log(1-c)|)$ for $v\le v_*<1$. As $c-v$ stays bounded below there, the absolute derivative of $\log(1+\log(1/(1-c)))$ is bounded. This precludes divergence in finite time. An interior limit continues, so the only possible finite end is regular collision. Analytic continuation at a regular collision follows from $W(v_*,v_*)>0$ and
\[
 \frac{J_0(u,v)}{u-v}=\int_0^1
 [W(v+\theta(u-v),v)+\theta(u-v)W_v(v+\theta(u-v),v)]\dd\theta .
\] The incoming slope is $-1$, and $R_*$ decreases thereafter along the diagonal.

\subsection{Gluing and attainability}
In the tangent region the expression $D+(u-v)q$ has coordinate curvatures zero and $(u-v)q''\le0$ by \eqref{eq:qprime}. In the stopping region both curvatures are nonpositive by monotonicity of $R_*$. At $u=c(v)$ the tangent gradient $(q,q+(u-v)q')$ agrees with the obstacle gradient by \eqref{eq:qprime}. At $u=v$ both derivatives equal $q$, so swapping coordinates preserves the gradient. The smooth continuation through a regular collision justifies these statements also in the limit there.

To verify separate concavity along a coordinate line, restrict first to a compact interior subinterval of one open quadrant. Split it at the diagonal and at a possible collision coordinate. In the resulting wedges crossings solve either $u=c(v)$ with $v$ fixed or $c(v)=u$ with $u$ fixed. The live solution is analytic up to and across any interior collision by the removable quotient. Thus there are only finitely many crossings on compact pieces unless a whole interval is a contact, in which case use the obstacle there. The first derivative is nonincreasing between switches and agrees at switches. This also avoids any assumption that the contact curve is monotone.

At $v=0$, $q(0)=0$ and $D(0)$ is independent of the sign. For $0<u<a_0$ the transverse derivative is $u\Psi_{r,v}(a_0,0)/a_0$. It changes sign with $r$, canceled by reflecting the coordinate. At $u=a_0$ the same formula agrees with the obstacle derivative, while above $a_0$ the obstacle is smooth across the axis. At the origin both gradients tend to zero. On the axis itself the constant inner section joins the concave outer pieces with derivative zero. For each fixed interior coordinate the formula is the obstacle near the opposite outer edge. The outer-edge line itself has concave perspective entropy. This establishes separate concavity on the closed square.

For the reverse bound stop on the obstacle. Else split the larger coordinate to $v$ and $c(v)$, preserving the proposed value exactly. At a diagonal $(t,t)$ below collision, split the coordinate due to speak next to $c(t)$ and $t-h$ with respective weights $h/(c(t)-t+h)$ and $(c(t)-t)/(c(t)-t+h)$. The upper branch stops. At $(t-h,t)$ split the larger coordinate to $c(t-h)$ and $t-h$. On the compact path down to zero, $c(s)-s$ has strictly positive minimum, so sufficiently fine steps are legal. Only the split across the diagonal can lose value. Its upper branch remains on the tangent line through the diagonal. On the lower side $x\mapsto F_\lambda(x,t)$ has curvature $(t-x)q''(x)$ in the reflected coordinates. Its deviation below that line, multiplied by a branch weight at most one, bounds the loss by
\[
 \int_{t-h}^t (x-t+h)(t-x)(-q''(x))\dd x\le \|q''\|_\infty h^3/6
\]
by the tangent remainder on the smaller-coordinate side. At zero split to $\pm a_0$ on the next coordinate, an exact step. For $N$ equal steps of size $v/N$ only one branch continues, with reach weight at most one. Thus the sum is $O(N^{-2})$. There is at most one initial split, two per move and one final split. Including a possible dummy start uses at most $2N+3$ alternating slots. Signed reflections preserve the construction. This proves leastness and Theorem~\ref{th:ode}.

\paragraph{Structural zeros.}
Use the same auxiliary kernels under two binary laws at total variation $\delta$. Their joint laws with the transcript are within $\delta$. A common mixture part of mass $1-\delta$ and conditioning on its binary indicator show that each conditional entropy of a variable with $m$ values changes by at most $\delta\log m+h(\delta)$. This is uniform in the transcript alphabet. Expanding $J,S_U$ and taking suprema gives
\[
 \sup_\lambda |V_\lambda(P)-V_\lambda(P')|
 \le12\delta\log 2+8h(\delta).
\]
Mixing a singular law with an arbitrarily small uniform component thus recovers the supports by continuity. Apply \eqref{eq:support} to those limits. For $R>0$ the infimum can be restricted to $\lambda\le\log 2/(\log 2+R)$ by comparison with $\lambda=0$. At zero discussion the interchange fails for identical fair bits. Every positive regularization has zero capacity there by $V_{\rho^2}=0$, whereas the limiting source has a full bit. Likewise at maximum key use \eqref{eq:dualcost} on the limiting supports. For example, on a three-atom binary table this evaluates $s(I)$ by first taking the regularization limit at each fixed positive price and then taking the supremum in \eqref{eq:dualcost}. Proposition~\ref{prop:hard} below concerns positive tables. We make no claim that its direct formula or the finite-horizon estimate extends to that boundary by interchanging limits.

\section{Maximum key and finite interaction}\label{sec:endpoint}
A different stopping problem gives a direct endpoint formula. The determinant of the tilted table is $\rho(1-a^2)(1-b^2)/(4Z^2)$. Independent terminal posteriors must therefore lie on one of the four outside edges. The endpoint reduction in \cite[Theorems 8--9 and Lemma 1]{lcv} subtracts the supremal residual joint entropy at independent leaves from $H(X\mid Y)+H(Y\mid X)$ to obtain $r(I)$. We justify the closure step directly for this square below. It is essential because a sequence with $J\to I$ need never have independent posteriors at finite stages.

\begin{prop}\label{prop:hard}
For a full-support dependent binary pair, write $c_* =h((1-\rho)/2)$ and use the signed wedge variables of Theorem~\ref{th:ode}. Put
\begin{align*}
 A_r(v)&=(1+rv)h\left(\frac{(1+v)(1+r)}{2(1+rv)}\right),\\
 D_r(v)&=(1-v)^2\left[c_*+2\int_0^v\frac{A_r(t)}{(1-t)^3}\dd t\right],
 & K_r(v)&=\frac{D_r(v)-A_r(v)}{1-v}.
\end{align*}
Then the endpoint sum cost, the unrestricted interactive common information in the sense of Tyagi \cite{tyagi}, is
\[
 s(I)=H(X,Y)-\frac{A_r(v)+(1-u)K_r(v)}{Z(a,b)},\qquad r(I)=s(I)-I .
\]
On either axis the residual is $c_*$ and one direction alone suffices.
\end{prop}
\begin{proof}
Here the auxiliary must arise by local interaction. Wyner's common information permits an unrestricted separating auxiliary \cite{wyner}, and the common part of G\'acs and K\"orner requires a deterministic function of either input \cite{gk}. The scaled edge payoff is $A_r(v)$ at $u=1$, since the other sign has probability $(1+v)(1+r)/(2(1+rv))$ of being positive after reflection. Denote the proposed extension by $B=A_r(v)+(1-u)K_r(v)$. Differentiation gives
\[
 A_r''=-\frac{1-r^2}{(1-v^2)(1+rv)},\quad D_r'=-2K_r,\quad
 K_r'=-\frac{K_r+A_r'}{1-v},\qquad K_r''=-\frac{A_r''}{1-v}.
\]
Thus $B_{uu}=0$ and $B_{vv}=A_r''(v)(u-v)/(1-v)$. At the diagonal both first derivatives equal $-K_r$ and at the axis $K_r(0)=0$, $K_r'(0)=-A_r'(0)$ with $A_r'(0)$ odd in $r$. This gives the same signed gluing as above. At the corners $D_r\to0$ by splitting the integral at a fixed point near one and using $A_r\to0$ on the tail. Since $B$ interpolates $A_r,D_r$, it too tends to zero there. The diagonal construction of Section~\ref{sec:biased} now uses contact $1$ at every step and the final split to $\pm1$. The same cubic bound holds with $-q''$ replaced by $-A_r''/(1-v)$ on a compact interval, since now $q=-K_r$. Every terminal posterior is independent and the expected residual tends to $B/Z$. On the axis, revealing the tilted sign leaves conditional entropy $c_*$.

Conversely $B/Z$ is continuous on the square and equals joint entropy on its edges. Put $L=(H-B/Z)_+$ as a function of the tilt and let $\eta(\epsilon)=\max_{I\le\epsilon}L$. Then $\eta(\epsilon)\to0$ by compactness and the determinant criterion. If $W$ is a random terminal tilt under the actual branch probabilities, separate concavity with the normalization of \eqref{eq:split} gives
\[
 \E H(W)\le B(a,b)/Z(a,b)+\eta(\epsilon)
             +(\log4)\,\E I(W)/\epsilon .
\]
Here $B(a,b)$ denotes the signed extension, which is nonnegative by interpolation. In any approximating sequence at maximum key, $\E I(W)=I(P)-J\to0$. Send the sequence index to infinity first and then $\epsilon$ to zero. Since $S_U=H(P)-\E H(W)$ and the actual directional costs sum to at least $S_U-J$, this proves the converse also after time sharing, disposal and closure.
\end{proof}

\paragraph{Elementary evaluation.}
The integral in Proposition~\ref{prop:hard} can be evaluated without quadrature. Define
\begin{align*}
 L_r(v)={}&\frac{r^2}{1+r}\log(1+rv)-\frac{1-r}{2}\left(\frac1{1-v}-1\right)\\
 &+\frac{(1-r)(3r+1)}{4(1+r)}\log(1-v)-\frac{1+r}{4}\log(1+v).
\end{align*}
Differentiation gives $L_r'=A_r''/(1-v)$ and $L_r(0)=0$. Integrating twice by parts yields
$D_r=A_r-(1-v)A_r'+(1-v)^2[A_r'(0)+L_r(v)]$.

\paragraph{Closure at fixed depth.}
For either fixed alternating list of $m\ge1$ speakers, the achievable pairs of \emph{auxiliary} values $(J,S_U)$ form a compact set. At a node preserve the mean of the changing coordinate and the two conditional averages of scaled terminal mutual information and joint entropy. These three numbers are convex combinations over the children with the coordinate weights. By Carath\'eodory's theorem at most four children with their subtrees suffice. Repeating at all retained nodes preserves the root pair. This count concerns total cost. Retaining $(J,i_X,i_Y)$ separately along with the mean would give the five-child Carath\'eodory bound. The padded four-ary trees of depth $m$ are parametrized by coordinates in the closed square and weights in simplexes subject to closed mean and unchanged-coordinate equations. Their root payoffs are continuous, even on zero-weight branches. This proves compactness. Independent time sharing can be included in the first split. In particular the minimum discussion at key $I$ is attained in the auxiliary problem and every positive-weight leaf there must have $I=0$. This is attainment of a first-order rate, without a finite-block claim.

\begin{theorem}[Price of a finite horizon]\label{th:rounds}
Fix a dependent positive binary table off the axes. With at most $m\ge1$ alternating messages and either prescribed starting terminal, denote the minimum discussion at maximum key by $r_m(I)$ and the finite auxiliary support by $V_{\lambda,m}$. Then
\[
 r_m(I)-r(I)=\Theta_P(m^{-2}).
\]
At a fixed price $0<\lambda<\rho^2$ with $0<v\le u<c(v)$,
\[
 V_\lambda(P)-V_{\lambda,m}(P)=\Theta_{P,\lambda}(m^{-2}).
\]
Both gaps are strictly positive at every finite $m$ under their stated hypotheses. The same lower bounds, including strict positivity, hold for auxiliary trees of depth at most $m$ whose choice of the next speaker is a function of the public history. In the endpoint problem require every positive-weight leaf to be independent. Only the first estimate is a comparison at a prescribed key rate.
\end{theorem}
\begin{proof}
Use $N=\lfloor(m-3)/2\rfloor$ for large $m$ in the constructions above. Their scaled losses are $O(N^{-2})$, giving the upper bounds after division by the initial $Z$. The finitely many smaller horizons are covered by increasing the upper constants. Full revelation by the prescribed first speaker reaches $J=I$ in one message, and silence gives a finite support deficit. For the lower bounds call the independent-leaf problem the hard problem and the priced problem the soft problem. Work under the barycentric weights in \eqref{eq:split}, so both coordinates are bounded martingales even for publicly adaptive choices of the next coordinate. Start at $(u_0,v_0)$ after reflection. Put $s_0=u_0+v_0$. Choose $0<\ell<v_0$ close enough and $\gamma>0$ small enough that $c(\ell)+\ell>s_0+\gamma$, using $c=1$ for the hard endpoint. Since $c(t)+t$ increases by the strict slope bounds and the continuation rule, the compact set
\[
 \{a,b\ge\ell,\ a+b\le s_0+\gamma\}
\]
inside the square has strictly positive minimum gap $g$ over the obstacle in the soft case. Indeed with smaller coordinate $t\ge\ell$ the larger is at most $s_0+\gamma-t<c(t)$. The same choice with $c=1$ contains no allowed hard terminal. Stop on first seeing a coordinate below $\ell$ or at a leaf. The stopped sum has expectation $s_0$. It is at least $-2$ everywhere and exceeds $s_0+\gamma$ unless a hit occurred or the terminal lies in the compact set. These events together have probability at least $\gamma/(s_0+\gamma+2)$.

In either problem let $F$ denote the scaled envelope. For $\ell\le t\le v_0$, $t\le y\le1$, there is a uniform $\kappa>0$ with $-F_{tt}(t,y)\ge\kappa(y-t)$ piecewise. In the tangent patch this follows from strict negativity of $q''$ on that compact interval or from the hard derivative above. On the obstacle it follows from strict $W$ at contact and the decrease of $R_*$ beyond it. Up to the stopping time clip the minimum of the two \emph{signed} coordinates in this fixed reflection to $[\ell,v_0]$. In particular a jump across zero is a hit even if it ends at large absolute bias. When it falls from $M$ to $M'$ along a branch, the changed coordinate traverses $[M',M]$ and the other is at least $M$. The tangent loss on that branch is at least
$\kappa\int_{M'}^M(t-M')(M-t)\dd t=\kappa(M-M')^3/6$, even on signed overshoots. A coordinate already at its exterior endpoint cannot change. More precisely the loss charged to child $x'$ of a split at $x$ is $F(x)+(x'-x)F'(x)-F(x')$ on that coordinate line. It is nonnegative by concavity and the integral over the traversed subinterval bounds it below even if the child is on the square boundary. At either fixed-coordinate edge use the same one-dimensional tangent. The linear term averages to zero. Expected tangent losses telescope to the initial value minus expected final envelope, and the soft problem also pays the final gap over the obstacle. On a hit the sum of all downward steps is at least $v_0-\ell$, hence their cubes sum to at least $(v_0-\ell)^3/m^2$. On the no-hit compact-terminal event the terminal loss is at least $g$ in the soft case. Multiplying the smaller of these two lower bounds by the retained probability gives the claimed order, omitting the second bound for hard terminals. Dividing by the initial $Z$ proves the bounds. The cubic-loss method has a precedent for a different terminal problem in \cite[Sect.~7.9]{bgpw}.
\end{proof}

\begin{cor}[Efficiency at vanishing discussion]
For a dependent full-support binary pair, put $\lambda_*=\sup_{S_U>0}J/S_U$ and let $\lambda_m$ be the same supremum for at most $m$ messages with the better starting direction. Off the axes $\lambda_m<\lambda_*<\rho^2$ for every finite $m\ge1$. On either axis $\lambda_1=\lambda_*$. Thus a strict limiting efficiency gain over one-way discussion occurs exactly when neither conditional channel is binary symmetric up to relabeling.
\end{cor}
\begin{proof}
The support is nonnegative by silence and Lipschitz in price since $S_U\le H(P)$. Hence $\lambda_*$ is the first zero of $V_\lambda$ and a contact price at the source. Revelation gives $\lambda_*>0$, and the curvature bound gives $\lambda_*\le\rho^2$. The conditional field of $Y$ given $X=x$ is $\atanh b+x\atanh\rho$, so its channel is binary symmetric precisely when $b=0$. The reverse criterion is $a=0$. On an axis with bias $u$, $V_\lambda>0$ exactly when $u<a_0$ for interior slopes, attained by splitting to the two axis contacts. This proves the axis claim.

Off the axes the first zero is strictly below $\rho^2$. As $\lambda\uparrow\rho^2$, $a_0\to0$ and on the live segment $0<c(v)-v\le a_0$ by $c'<1$. Fix any $0<\epsilon<1$. On $[\epsilon/2,\epsilon]$, the diagonal $W$ at price $\rho^2$ is uniformly positive. If the solution remains live there, writing $J_0/(c-v)$ as the integral average on $[v,c]$ shows $c'\to-1$ uniformly there. Thus $(c-v)'\le-1$ for prices sufficiently near $\rho^2$, impossible over that whole interval when $a_0<\epsilon/2$. Taking $\epsilon$ equal to the smaller bias gives contact before the limiting price.

Let $E_m$ denote the scaled value at depth $m$ allowing either next coordinate. It starts at $\Psi$ and iterates the maximum of the two single-coordinate concave envelopes. Indeed the optimal mean-constrained average on one line uses at most two points. In a finite mixture with three distinct points one may perturb the weights preserving mass and mean until one vanishes, choosing the direction that does not decrease payoff. Iteration reduces to chords. Parametrize endpoints at a point $x$ by $x-s(x+1),x+t(1-x)$ for $0\le s,t\le1$. Interpolation is continuous even at a collapsed chord by assigning the common value. Maximizing over the compact parameter square and taking the better coordinate thus preserves joint continuity in price and state. We show $E_m=\Psi$ throughout a neighborhood of the source and $\lambda_*$ by induction. At this contact both coordinate curvatures of $\Psi$ are strictly negative, by strict positivity of $W$ on the stopping region off the axes, including regular collision.

At the base point the two tangent lines to $\Psi$ strictly dominate $E_{m-1}$ at every other point of their respective coordinate lines. Indeed they support $F_\lambda$. At a strict stopping point this follows by local strict curvature and concavity. At a live boundary $u=c(v)>v$ only the larger-coordinate tangent has an affine interval, $[v,c(v)]$. To the left of $v$ the swapped patch has strict curvature nearby, and to the right of $c(v)$ so does the obstacle. Every point of $[v,c(v))$ has strict finite-depth deficit by Theorem~\ref{th:rounds} and its adaptive lower bound, or by strict majorization at depth zero. The smaller-coordinate slice has strict curvature on both sides. At a diagonal collision the incoming slope $-1$ gives a strictly curved swapped patch just below and strictly curved obstacle just above. A diagonal strictly after collision lies locally on the obstacle. In all these cases separate concavity extends local strict separation from the tangent to the rest of the line, including points across the axes.

For the uniformity step, take a small product neighborhood in price and the two coordinates where $E_{m-1}=\Psi$ by induction and both second derivatives of $\Psi$ are bounded above by a negative constant. Shrink it and choose $\epsilon>0$ so that moving either coordinate by at most $\epsilon$ stays in the original neighborhood. All such alternatives lie below the new tangent by curvature. On the rest of the first slice use the compact set $|x-a|\ge\epsilon/2$ at the original base point $(a,b)$. The tangent gap over $E_{m-1}$ there has a strictly positive minimum. It persists uniformly by joint continuity as the price and the base point move slightly. If $|a'-a|<\epsilon/2$ this covers every $|x-a'|\ge\epsilon$. The second slice is identical. Averaging these affine bounds over any split and allowing the point mass proves equality for both hulls in the smaller neighborhood. No continuity of the contact curve in the price was assumed.

This proves the induction. Taking a slightly smaller price in this neighborhood gives zero depth-$m$ support and the strict ratio loss. For either fixed starting order the limiting first-order efficiency $\lim_{R\downarrow0}K_P(R)/R$ with the corresponding horizon is the supremum of the positive-rate ratios by concavity and $K_P(0)=0$. Since $R\ge S_U-J$, this equals $s/(1-s)$ for the corresponding supremum $s$ of $J/S_U$, with the same conclusion for the unrestricted curve. Mixing directions cannot increase the best ratio, by $S_U$-weighted averaging. This agrees with the operational key-bits-per-interaction-bit convention of \cite[Propositions 2 and 4 and Theorem 3]{lcv}. One longer finite tuple with a strictly larger slope, diluted by silence, then improves on the given horizon for all sufficiently small positive rates. No rate of convergence for these ratios follows from Theorem~\ref{th:rounds}. On a biased axis the limiting efficiency assertion alone does not determine the positive-rate curve.
\end{proof}

\begin{example}[Changing the sign at fixed absolute tilts]\label{ex:biased}
Use bits for this example. Put $(u,v)=(1/2,1/4)$ and take $r=1/2$ or $-1/2$. In the reflected coordinates, listing $+1$ first at each terminal, the laws are
\[
 P_+=\frac1{68}\begin{pmatrix}45&9\\5&9\end{pmatrix},
 \qquad
 P_-=\frac1{20}\begin{pmatrix}5&9\\5&1\end{pmatrix}.
\]
Even the fair $Y$ marginal in $P_-$ does not put this law on an axis. The two conditional channels are both asymmetric. At maximum key a single $X$ message must reveal $X$ in the auxiliary problem. Indeed its posterior still has the original conditional $Y$ laws for every surviving $X$ value. These laws differ, so independence requires a single surviving row. The same argument applies to columns. Thus the better one-way cost is $\min(H(X),H(Y))-I$, including closure by the fixed-depth argument.

For the unrestricted residual, $B=A_r/3+2D_r/3$ at $v=1/4$, and the two normalizers are $17/16$ and $15/16$. Substitution in Proposition~\ref{prop:hard} gives the following rounded values per sample.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Law & $I$ & $B/Z$ & Best one-way $r_1(I)$ & $r(I)$ & $s(I)$\\
\midrule
$P_+$ & 0.123982 & 0.727367 & 0.609556 & 0.591971 & 0.715954\\
$P_-$ & 0.146793 & 0.873365 & 0.734498 & 0.714340 & 0.861133\\
\bottomrule
\end{tabular}
\end{center}
The last two columns are the edge inputs for a full-rate key and for a full-exponent independence test respectively. Dropping the factor $Z$ would change the residual in opposite directions in the two rows.
\end{example}

\parttitle{Part II}{A common converse for public protocols}
\section{Reconstructing a legal one-sample interaction}\label{sec:repair}

Both tasks require us to study a protocol on an atypical set of executions. Conditioning a valid protocol on successful agreement or on acceptance of the null may destroy independence and the local Markov properties of the messages. We first bound the cost of restoring those properties. Even for two independent fair input bits, selecting equality creates a full bit of dependence. We must amortize the relative entropy of selection over all samples even when selection uses a private output. This section adapts the product calculation of Suruga \cite[Construction 5.1 and proof of Lemma 5.1]{suruga}. The deterministic formulation there can incorporate tapes in the input. Here we work directly with stochastic kernels and a selected public context. The endpoints of the product will be stochastic kernels even when the original network uses deterministic messages, because the reduction hides some of the network data.

\begin{lemma}[Crossed reconstruction]\label{lem:reconstruct}
Let $P$ be the law of a finite two-party interaction on input law $\mu^n$ with independent public context $M$ and stochastic transcript $T$. At each prefix the speaker is publicly determined and the kernel uses only that speaker's block, $M$ and the prefix. All alphabets are finite, and early leaves can be padded with constants. Let $Q\ll P$ on $(X^n,Y^n,M,T)$ have $\KL(Q\Vert P)\le d$. Under $Q$ choose $I$ uniformly and independently from $\{1,\ldots,n\}$. Write
\[
 V=(M,I,X_{<I},Y_{>I},T).
\]
There exists a legal one-sample interaction $\Pi$ with input $\mu$ and auxiliary $V$ such that
\begin{equation}\label{eq:repair}
 D(Q_{X_IY_IV}\Vert\Pi_{XYV})\le d/n.
\end{equation}
\end{lemma}
\begin{proof}
Fix a context $m$ of positive $Q$ probability and suppress it. Denote the selected law given $m$ again by $Q$. Construct
\[
 P_*(x^n,y^n,t)=\mu^n(x^n,y^n)
 \prod_{j:\,X} Q(t_j\mid x^n,t_{<j})
 \prod_{j:\,Y} Q(t_j\mid y^n,t_{<j}).
\]
On unused histories take arbitrary stochastic defaults. Each kernel minimizes the corresponding conditional cross entropy under $Q$ among all kernels with those arguments. Explicitly, if $A_j$ denotes the block of the sender at prefix $T_{<j}$, the difference
\[
 D(Q\Vert P(\cdot\mid m))-D(Q\Vert P_*)
 =\sum_j \E_Q D\big(Q_{T_j\mid A_j,T_{<j}}\Vert
                      P_{T_j\mid A_j,T_{<j},m}\big)
\]
is nonnegative. This uses locality of $P$ only. In general $Q$ does not factor as the selected kernels in $P_*$.

With index $i$ fixed, publicly sample $X_{<i}$ from its selected marginal independently of the fresh input $(X_i,Y_i)\sim\mu$. The $X$ party sends $Y_{>i}$ drawn from $Q(\cdot\mid X_{\le i})$. Simulate the transcript by using $Q$ kernels conditioned on the public prefix and, respectively,
$(X_{\le i},Y_{>i})$ and $(X_{<i},Y_{\ge i})$.
These are legitimate local arguments. The suffix $Y_{>i}$ is actually sent by $X$. It need not be independent of $X_i$ under the target law. Call the resulting law on $(X_{\le i},Y_{\ge i},T)$ $\Pi_i$ and the corresponding selected marginal $Q_i$. On $Q$ support,
\begin{equation}\label{eq:product}
 \prod_{i=1}^n \Pi_i =
 P_*(x^n,y^n,t)\prod_{i=1}^{n-1}Q(x_{\le i},y_{>i},t).
\end{equation}
All terms are point probabilities at projections of the same $(x^n,y^n,t)$. Fresh inputs give $\mu^n$. The other factors before simulation multiply to
\[
 \prod_{i=1}^n Q(x_{<i})Q(y_{>i}\mid x_{\le i})
 =\prod_{i<n} Q(x_{\le i},y_{>i})
\]
by pairing each conditional with the next marginal. At every adjacent pair $i,i+1$, the $X$ steps from $i$ and the $Y$ steps from $i+1$ make exactly $Q(t\mid x_{\le i},y_{>i})$. The unpaired $Y$ steps at $1$ and $X$ steps at $n$ are precisely the two products in $P_*$. Dropping them would change the divergence.

Generate a law $G$ by drawing $(X^n,Y_n,T)$ from $Q_n$ and then drawing $Y_i$ backwards with $Q(Y_i\mid X_{\le i},Y_{>i},T)$. Use normalized defaults off the support to obtain a probability law even on paths absent under $Q$. For $i<n$ the backward factor on $Q$ support is $Q_i(x_{\le i},y_{\ge i},t)/Q(x_{\le i},y_{>i},t)$. This gives
\[
 G=\frac{\prod_i Q_i}{\prod_{i<n}Q(x_{\le i},y_{>i},t)}
\]
on $Q$ support. Logarithms and expectation in \eqref{eq:product} yield
\[
 \sum_i D(Q_i\Vert\Pi_i)=D(Q\Vert P_*)-D(Q\Vert G)\le D(Q\Vert P(\cdot\mid m)).
\]
Choose $M$ with law $Q_M$ independently of the fresh pair. Both $I$ and the initial context are public in the construction. Write $Q^m$ for the selected law conditional on $m$. The final divergence is
\[
 \sum_m Q_M(m)\,\frac1n\sum_i D(Q_i^m\Vert\Pi_i^m)
 \le\frac{D(Q\Vert P)-D(Q_M\Vert P_M)}{n}.
\]
Additional slots for public draws and the sent suffix are permitted. This proves \eqref{eq:repair}, including when the source has zeros.
\end{proof}

\subsection{Two continuity estimates}
The alphabet of $V$ can be arbitrarily large. The first estimate below removes it from the constants. The second concerns the initial source before revealing any transcript.

\begin{lemma}[Entropy on a fixed alphabet]\label{lem:cont}
Put \(B(m)=2\sqrt{(\log m)^2+2\log m+2}\). For $Q\ll P$ on $(Z,V)$ with $|\mathcal Z|=m$,
\begin{equation}\label{eq:entropy}
 |H_Q(Z\mid V)-H_P(Z\mid V)|\le B(m)\sqrt{D(Q\Vert P)} .
\end{equation}
If $D(Q_{Z^nH}\Vert\mu_Z^n P_H)\le d$, then
\begin{equation}\label{eq:root}
 |H_Q(Z^n\mid H)-nH(\mu_Z)|\le B(m)\sqrt{nd}.
\end{equation}
Both bounds allow zeros in the reference law.
\end{lemma}
\begin{proof}
Use square roots of joint masses as coordinates. For a nonnegative array $x$ with $\|x\|_2\le1$, set
\[
 w_v=\sum_z x_{zv}^2,\qquad
 \mathcal H(x)=-\sum_{z,v}x_{zv}^2\log(x_{zv}^2/w_v),
\]
omitting zero terms. At unit norm this is the conditional entropy. On positive entries the derivative is $-2x_{zv}\log(x_{zv}^2/w_v)$. For any probability vector $p$ on $m$ points and $Z\sim p$, the surprise $U=-\log p(Z)$ obeys
\[
 \Pr(U>u)\le\min(1,me^{-u}),\qquad
 \E U^2=\int_0^\infty 2u\,\Pr(U>u)\dd u\le(\log m)^2+2\log m+2.
\]
Apply this on each nonzero column with probabilities $x_{zv}^2/w_v$ and sum with weights $w_v$. The gradient norm is at most $B(m)$ on the segment from $\sqrt P$ to $\sqrt Q$, since every point has norm at most one. Coordinates zero at both ends can be omitted. The remaining entries are positive on the open segment and $\mathcal H$ is continuous at its endpoints, including columns that vanish. Integrating along the segment proves \eqref{eq:entropy} by Jensen's inequality, since
\[
 D(Q\Vert P)\ge -2\log\sum_{z,v}\sqrt{P(z,v)Q(z,v)}
 \ge \|\sqrt P-\sqrt Q\|_2^2 .
\]
For \eqref{eq:root} let $V_i=(H,Z_{<i})$ and
$d_i=D(Q_{Z_i V_i}\Vert\mu_Z Q_{V_i})$. The divergence chain rule gives
$\sum_i d_i\le d$. Apply \eqref{eq:entropy} to each term of the conditional entropy chain, then use $\sum_i\sqrt{d_i}\le\sqrt{nd}$.
\end{proof}

\subsection{A directional charge}
For any real $c$ and $a,b\ge0$, write the prices in the order of the two endpoints and let
\[
 h_e(c;a,b)=\max_{(t,x,y)\in\cD_e}(ct-ax-by),\qquad
 \phi=cI(X;Y)-aH(X\mid Y)-bH(Y\mid X).
\]
The compact core suffices in the maximum, even if one or both prices vanish. For $c\le0$ the support is zero since silence attains zero. We write $\phi_Q(X;Y\mid M)$ for the same linear functional applied conditionally. The next statement controls the final conditional $\phi$ by its original, unselected one-copy value.

\begin{prop}\label{prop:single}
In Lemma~\ref{lem:reconstruct}, with pair law $\mu=\mu_e$ and $c>0$, $c+a+b\le1$,
\begin{align}
 n\phi_{\mu_e}-\phi_Q(X^n;Y^n\mid M,T)
 &\le nh_e(c;a,b)+A_e\sqrt{nd},\label{eq:edge}\\
 A_e&=B(|\mathcal X||\mathcal Y|)+B(|\mathcal X|)+B(|\mathcal Y|).\nonumber
\end{align}
\end{prop}
\begin{proof}
Write $g=-\phi=(c+a+b)H(X,Y)-(c+b)H(X)-(c+a)H(Y)$. For any law, condition throughout on $M,T$. Then
\[
 g(X^n;Y^n)\le\sum_i g(X_i;Y_i\mid X_{<i},Y_{>i}).
\]
Unlike the exact reduction \eqref{eq:common}, the last term of \eqref{eq:crossentropy} must now be retained. Set $\Gamma=\sum_i I(X_i;Y_{>i}\mid X_{<i})=\sum_i I(Y_i;X_{<i}\mid Y_{>i})$ by telescoping. Let $\Delta=\sum_i I(X_{>i};Y_i\mid X_{\le i},Y_{>i})$. The conditional single-coordinate $X,Y$ marginal entropy sums fall short of their block counterparts by $\Gamma$ each. The joint sum changes by $\Delta-\Gamma$ on expanding first in $X_i$ and then in $Y_i$. Thus the right side minus the left is $c\Gamma+(c+a+b)\Delta\ge0$.

The coordinate sum is $n g_Q(X_I;Y_I\mid V)$ because $V$ includes the independent uniform index. On the reconstructed interaction,
$g_\Pi(X;Y\mid V)-g_{\mu_e}=cJ-ai_X-bi_Y\le h_e(c;a,b)$
by \eqref{eq:JS} and independent time sharing of the public context. Apply \eqref{eq:entropy} to the three conditional entropies with divergence bounded by \eqref{eq:repair}, then multiply by $n$. Each coefficient has magnitude at most one. This proves \eqref{eq:edge} without replacing the selected initial pair by a product law.
\end{proof}

\section{A weighted entropy inequality on the network}\label{sec:factor}
We allow, in this section and in the key theorem, independent extra blocks $W_U$ identically shared by vertices in $U$, $|U|\ge2$. Each block has a fixed finite one-copy alphabet. Each block supplies $n$ independent copies under the original law, independent of the noisy pairs, the seed and the tapes. Index the shared blocks by $\mathcal J$, using $U$ also for the terminal set of its block. A block $q$ is either a noisy edge or a shared block, and $q\subseteq B$ means that all its terminals belong to $B$. Let $m_0=|E|+|\mathcal J|$, $v_0=|V|$. At fixed $n$ the data, seed, message and output alphabets and the number of slots are finite. A tape value therefore specifies one of finitely many deterministic tables of responses and outputs on all local histories. Pushing forward the tape law gives a finite table law even for an arbitrary private randomness space. Include this table in the terminal data $Z_v$ whenever tapes are present. Thus in Part II $Z_v$ denotes all the data for the entire block at $v$, $Z_B=(Z_v:v\in B)$ and $Z=Z_V$. The tables are independent under $P$ because they are functions of separate tapes, with entries for every possible seed.

For nonnegative $\theta,(a_v)$ with $\theta+\sum_v a_v=1$, give nonnegative weights to nonempty proper sets $B\subset V$ satisfying
\begin{equation}\label{eq:cover}
 \sum_{B\ni v}\lambda_B=\theta+a_v,\quad
 c_q=\theta-\sum_{B\supseteq q}\lambda_B,\quad
 \Lambda=\sum_B\lambda_B\le v_0 .
\end{equation}
Indeed $\Lambda\le\sum_v(\theta+a_v)\le v_0$ since every set is nonempty. Also $-\min(a_u,a_w)\le c_{uw}\le\theta$ by coverage at either endpoint. With $Z$ denoting the collection of observations and $D$ any conditioning data, put
\begin{equation}\label{eq:phi}
 \Phi_Q(Z\mid D)=\theta H_Q(Z_V\mid D)
 -\sum_B\lambda_B H_Q(Z_B\mid Z_{B^c},D).
\end{equation}
A pair alone contributes $\phi$ of the preceding section with prices $c_e,a_u,a_w$. Indeed sets containing both endpoints have weight $\theta-c_e$, and those containing $u$ alone or $w$ alone have weights $c_e+a_u$ and $c_e+a_w$. The resulting expression is
\[
 c_e H(X,Y\mid D)-(c_e+a_u)H(X\mid Y,D)-(c_e+a_w)H(Y\mid X,D).
\]
A shared variable contributes $c_U H_Q(W_U^n\mid D)$ on a block since any complementary copy determines all remaining copies. In the following support $H(W_U)$ is the one-copy entropy and $(x)_+=\max(x,0)$. Define
\[
 H_\lambda=\sum_{e=uw}h_e(c_e;a_u,a_w)
 +\sum_{U\in\mathcal J}(c_U)_+H(W_U).
\]

\begin{theorem}[Uniform transcript bound]\label{th:factor}
Let $P$ be the original execution law on blocks, tables, seed and all protocol variables, $Q\ll P$ with $D(Q\Vert P)\le d$, and $T$ any public transcript, possibly with a final local output appended. Write $m_q$ for the size of the one-copy alphabet of block $q$, using the joint alphabet on a noisy edge. Then
\begin{equation}\label{eq:upper}
 \Phi_Q(Z\mid S)-\Phi_Q(Z\mid S,T)
 \le nH_\lambda+C_1\sqrt{nd}+(C_2-1)d,
\end{equation}
where one may take
\begin{align*}
 C_1&=\sum_e A_e+(1+2v_0)\sum_e B(m_e)+\sum_{U\in\mathcal J} B(m_U),\\
 C_2&=1+v_0(m_0+v_0).
\end{align*}
All weights can be scaled by homogeneity. The error constants depend only on the graph, the shared blocks and the one-copy alphabet sizes. They are uniform over the source probabilities, the number of messages, private table sizes and the public seed alphabet.
\end{theorem}

\subsection{Ordering the data}
Process shared blocks singly, then noisy pairs with $c_e\le0$ singly. Order the vertices, orient each remaining edge from the earlier vertex to the later one, and process all outgoing edges of each vertex as a single star, in vertex order. Finally process each private table singly. This gives $N\le m_0+v_0$ classes with full data $W_j$ and terminal observations $U_{j,v}$. Write $H_j=(S,W_{<j})$. For $D$ either empty or $T$, the chain rule gives
\begin{align}
 \Phi_Q(Z\mid S,D)&=\sum_j\Phi_Q(U_j\mid H_j,D)+\mathcal E_Q(D),\label{eq:class}\\
 \mathcal E_Q(D)&=\sum_{B,j}\lambda_B
 I_Q(U_{j,B};U_{>j,B^c}\mid U_{j,B^c},H_j,D).\nonumber
\end{align}
For clarity $U_{j,B}$ collects class $j$ observations at vertices of $B$, and $U_{>j,B^c}$ collects all later observations in the complement. The full class data are equivalent to the collection of its observations, even when a shared block has several copies. The chain term of $H_Q(Z_B\mid Z_{B^c},S,D)$ is exactly
\[
 H_Q(U_{j,B}\mid U_{j,B^c},H_j,D,U_{>j,B^c}).
\]
Indeed the past comes from the earlier $B$ terms together with the complementary observations. Removing just the future complementary observations creates the indicated term with positive sign. To bound the initial error by $N\Lambda d$, observe that under $P$ the two arguments are conditionally independent at initialization by independence of classes. For any such $L,R$ given $C$,
\[
 D(Q_{LRC}\Vert P_C P_{L\mid C}P_{R\mid C})
 =I_Q(L;R\mid C)+D(Q_C\Vert P_C)
   +\sum_{A=L,R}D(Q_{A\mid C}\Vert P_{A\mid C}\mid Q_C).
\]
Data processing therefore bounds each selected mutual information by $d$. The final term is nonnegative and enters the decrement with a minus sign.

A table at $v$ contributes $-a_v H_Q(W_j\mid H_j,D)$, with nonpositive decrement. Its independence under $P$ alone would not permit discarding it under $Q$. For a shared variable with positive $c_U$, bound its decrement by the initial entropy times $c_U$, then apply \eqref{eq:root}. A nonpositive coefficient gives a nonpositive decrement. For an isolated pair at prices $(c,a,b)$ the decrement is
\[
 c I_Q(T;X,Y\mid H_j)
 -(c+a)I_Q(T;X\mid Y,H_j)-(c+b)I_Q(T;Y\mid X,H_j).
\]
Here $X,Y$ are whole blocks. For $c\le0$ this is nonpositive since $c+a,c+b\ge0$ by \eqref{eq:cover}. The argument needs no Markov property under $Q$.

\subsection{Why the center of a star matters}
Suppose the center is $u$ and its incident outgoing blocks are $(X_i,Y_i)$, $1\le i\le m$, with the $X_i$ at $u$ and the $Y_i$ at vertices $v_i$, allowing repetitions. Set $X=X_{1:m},\, Y=Y_{1:m}$, $a_i=a_{v_i}$ and
\[
 M_i=(X_{>i},Y_{<i}).
\]
For any joint law and any common conditioning (suppressed), we claim
\begin{equation}\label{eq:star}
 \Phi(U_{\rm star})\ge\sum_i\phi_i(X_i;Y_i\mid M_i)
\end{equation}
with coefficients $(c_i,a_u,a_i)$. To see this, write $Y_B$ for the observations at leaves in $B$. Expanding \eqref{eq:phi} at the center gives
\[
 -a_u H(X,Y)+\sum_{B\ni u}\lambda_B H(Y_{B^c})
 -\sum_{B\not\ni u}\lambda_B H(Y_B\mid X,Y_{B^c}).
\]
Order the leaf coordinates by $i$, even if several have the same owner. In the positive terms condition each $Y_i$ on all earlier $Y$'s, decreasing entropy. In the negative terms retain $X$ and every earlier $Y$, but remove all later complementary $Y$'s, increasing entropy before multiplication by the negative sign. The two weights on coordinate $i$ are
\[
 \sum_{B:\,u\in B,\,v_i\notin B}\lambda_B=c_i+a_u,\qquad
 \sum_{B:\,u\notin B,\,v_i\in B}\lambda_B=c_i+a_i .
\]
Using $\sum_i H(Y_i\mid Y_{<i})=H(Y)$ gives the lower bound
\[
 -a_uH(X\mid Y)+\sum_i c_i I(X;Y_i\mid Y_{<i})
 -\sum_i a_i H(Y_i\mid X,Y_{<i}).
\]
Subtract the right side of \eqref{eq:star}. The difference is
\begin{align*}
 &\sum_i c_i\{I(X_{>i};Y_i\mid Y_{<i})+I(X_{<i};Y_i\mid X_i,M_i)\}\\
 &\quad +a_u\left[\sum_i H(X_i\mid Y_i,M_i)-H(X\mid Y)\right]\\
 &\quad +\sum_i a_i[H(Y_i\mid X_i,M_i)-H(Y_i\mid X,Y_{<i})]\ge0.
\end{align*}
In the first line expand $X$ in the order $X_{>i},X_i,X_{<i}$, subtracting the middle contribution $I(X_i;Y_i\mid M_i)$. The center bracket uses the reverse $X$ chain and discards $Y_{>i}$, and the leaf brackets discard $X_{<i}$. Grouping only the positive coefficients makes the first line nonnegative. Thus the final star may be split even under the selected law.

\subsection{Simulating one edge}
Condition under the original law on $H_j,M_i$. These are independent of the pair $i$. Let the center simulate one party, and let the coalition of all other vertices simulate the other. All incoming positive edges at $u$ have already been exposed. Within the star, for $l<i$ the center draws $X_l$ conditional on the public $Y_l$, and for $l>i$ the coalition draws $Y_l$ conditional on the public $X_l$. All still hidden nonstar edges are internal to the coalition. Each side generates its private tables. Conditional on the context, the two sides' auxiliary randomness is independent. At any fixed transcript prefix the local consistency conditions on these draws factor between the sides. Thus the marginalized transcript has legal stochastic kernels on the pair, even for a table reused at many slots. The appended local output obeys the same rule. Data processing bounds the divergence of this marginal under selection by $d$.

The star orientation only orders the arguments. When it reverses the original naming of an edge, its directional rates and prices are swapped together. Since $0<c_i\le\theta$ and $a_u+a_i\le1-\theta$, Proposition~\ref{prop:single} applies to each simulated pair.

Apply \eqref{eq:star} with final conditioning $(T,H_j)$ and \eqref{eq:edge} with context $(H_j,M_i)$. Initially the original star contributes $n\sum_i\phi_{\mu_i}$. The selected initial value is at most this plus
\[
 (\theta+2\Lambda)\sqrt{nd}\sum_{i\ {\rm in\ star}}B(m_i).
\]
Indeed the initial functional is
\[
 (\theta-\Lambda)H_Q(W_j\mid H_j)+
 \sum_B\lambda_B H_Q(U_{j,B^c}\mid H_j).
\]
Expand each entropy in edge order. The contribution of one edge is the entropy of its observed projection given $H_j$ and the preceding projections. Under $P$ that projection consists of independent copies, independent of this context. Under $Q$ the joint divergence from that reference is at most $d$ by data processing. Equation~\eqref{eq:root} bounds the change by $B(m_i)\sqrt{nd}$, also when only one endpoint is present. The sum of absolute coefficients is at most $\theta+2\Lambda$. This proves the claimed bound without using the alphabet of the whole star.

Each positively priced edge thus pays $A_e\sqrt{nd}$ for reconstruction and at most $(1+2v_0)B(m_e)\sqrt{nd}$ for its initial terms. Each shared block pays at most $B(m_U)\sqrt{nd}$ since $c_U\le1$. The only remaining error is $N\Lambda d\le(m_0+v_0)v_0d$ from \eqref{eq:class}. This proves \eqref{eq:upper} with the displayed constants. \hfill$\square$

\section{From an entropy bound to the key region}\label{sec:key}
We prove Theorem~\ref{th:key} and Corollary~\ref{cor:total}. In the optional shared-block extension include one variable $0\le t_U\le H(W_U)$ for each such block. In \eqref{eq:omni} and the key inequality of \eqref{eq:key} sum over all blocks. Only noisy pairs incur edge discussion charges.

\subsection{A construction with individual budgets}
Fix feasible allocations. For the construction convert all rates to bits by dividing by $\log 2$. Run the pair codes independently, on the same $n$ samples, and extract independent strings from the shared variables. For a shared source of entropy $H>0$, take $\delta_n\downarrow0$ slowly so the set of strings of probability at most $2^{-n(H-\delta_n)}$ has mass tending to one. This follows from the law of large numbers for the information density. Assign these atoms greedily to a lightest bin among $2^{\ell}$ bins with $\ell=\lfloor n\min(t_U,H-2\delta_n)\rfloor$ for large $n$. The largest and smallest masses differ by at most the largest assigned atom by induction, so total imbalance is at most $2^{-n\delta_n}$. Assign atypical strings arbitrarily.

Similarly convert uniform alphabets to bits by balanced bins with a diverging sublinear log margin. For example, from an alphabet of size $M_q$ on a positive-rate pair take $\ell_q=\max(0,\lfloor\min(nt_q,\log_2 M_q-\sqrt n)\rfloor)$. Then $\ell_q/n\to t_q$ and the variation error for an ideal uniform alphabet is at most $2^{\ell_q}/M_q$ when $\ell_q>0$. Take empty strings at zero allocation. Since the number of blocks is fixed, a common diagonal sequence realizes every limiting triple with vanishing rate slack. The joint law of all local outputs and transcripts is within vanishing total variation of agreed, mutually independent uniform strings independent of those transcripts. Choose independent code randomness, including separate components of any public seed. The variation error from replacing the outputs on one edge by identical uniform copies independent of its actual public view is at most the sum of the disagreement and secrecy defects. A telescoping replacement gives the sum bound for the joint experiment.

Vertex $v$ publishes $\lceil ny_v\rceil+\lceil\sqrt n\rceil$ binary linear forms of its incident coordinates. Choose their coefficient rows independently and uniformly on those coordinates. For any active vertex $a$, a nonzero difference compatible with its observations has a set $B$ of endpoints of changed blocks excluding $a$. There are at most $2^{\sum_{q\subseteq B}\ell_q}$ such differences for that $B$. Each row at a vertex in $B$ annihilates a given difference with probability $1/2$, independently. Thus the probability of a collision for any active decoder is bounded by
\[
 |A|\sum_{B\in\cB_A}2^{\sum_{q\subseteq B}\ell_q-\sum_{v\in B}(\lceil ny_v\rceil+\lceil\sqrt n\rceil)}
 \le |A|\,|\cB_A|\,2^{-\lceil\sqrt n\rceil}.
\]
Fix a successful matrix. All active vertices can reconstruct the whole ideal string. Extend a basis of the row space to a basis of the dual of the coordinate space. The additional evaluations are uniform and independent of the published values. Indeed if the matrix has rank $d$ on $L=\sum_q\ell_q$ bits, the basis change gives $L$ independent uniform bits and the public forms depend only on the first $d$. In particular $L-d\ge0$. Each string has length $nt_q-o(n)$ and $d$ is at most the number of rows, $ny(V)+O(\sqrt n)$ for fixed $V$. Thus $L-d\ge nk-o(n)$ by \eqref{eq:key}. The rounding cost is $O(\sqrt n)$, while the incoming pair codes may approach their rates more slowly. Use $\min(\lfloor nk\rfloor,L-d)$ of them. Choose a fixed fallback for inconsistent inputs. Total variation contracts under these maps, and replacement of the ideal transcript marginal by the real one costs at most another copy of the error. This proves achievability, even for budgets with zero limiting coordinates.

\subsection{Which linear inequalities suffice?}
Return to nats. Extend the candidate set downwards in $k$ to negative values. It is convex by linearity of the constraints and convexity of the edge regions. It is closed since one can restrict to compact edge cores and $0\le y_v\le R_v$ on any convergent sequence. Its finite supports have directions $(\theta,-a)$ with $\theta,a_v\ge0$. Normalize as in \eqref{eq:cover}. For given edge data the largest value of $\theta k-\sum_v a_v R_v$ is
\[
 \theta\sum_q t_q-\sum_{e=uw}(a_u r_{eu}+a_w r_{ew})
 -\min_{y\ge0:\ \eqref{eq:omni}}\sum_v(\theta+a_v)y_v .
\]
The last linear program is feasible, with dual maximizing
$\sum_{B\in\cB_A}\lambda_B\sum_{q\subseteq B}t_q$ subject to $\lambda\ge0$ and $\sum_{B\ni v}\lambda_B\le\theta+a_v$. This polytope is compact. Pad by singletons to exact coverage without changing the objective. Maximization over the compact edge cores interchanges with minimization over the dual polytope by the bilinear minimax theorem. Hence the exact support is
\begin{equation}\label{eq:dual}
 \min_{\lambda\ \mathrm{satisfying}\ \eqref{eq:cover},\ \supp\lambda\subseteq\cB_A}
 H_\lambda .
\end{equation}
In detail the function after inserting the dual is
\[
 \sum_q\left(\theta-\sum_{B\supseteq q}\lambda_B\right)t_q
      -\sum_{e=uw}(a_u r_{eu}+a_w r_{ew}).
\]
It is continuous and affine in each group of variables on two compact convex sets. After interchange the independent maxima are precisely $h_e$ and $(c_U)_+H(W_U)$. This argument never divides by a price. Singletons are allowed since $|A|\ge2$, no block is contained in one, and the dual set remains nonempty even if some cover totals are zero. When $\theta=0$ the support is zero.

\paragraph{Projection onto the sum of the rates.}
For total cost alone, the minimum of $y(V)$ at fixed pair rates is $\sum_e t_e-C_A(t)$ by the same dual, now with unit coverage. Each fractional coefficient of $t_e$ is in $[0,1]$ by coverage at either endpoint, and $\Lambda_A$ is nonempty and compact. Hence $C_A$ is continuous as well as homogeneous and nondecreasing. It is the largest possible key for that allocation. For shared blocks the same formula uses all $q$, with $s_U(t_U)=t_U$ and upper limit $H(W_U)$. For $C_A(t)>k$ scale the entire vector $t$ by $k/C_A(t)$. The scaled vector has capacity $k$, and neither the reconciliation cost nor the cost of the linear forms increases. More explicitly, at fixed $t$ the minimum total charge is $\sum_e s_e(t_e)-C_A(t)$. Scaling reduces this charge by at least the same proportion by convexity of $r_e$ and nonnegativity of the minimum $y(V)$. The objective $\sum_e s_e(t_e)-k$ also decreases under scaling. Both minima can therefore be taken at $C_A(t)=k$. The feasible allocation box cut by $C_A(t)\ge k$ is compact and both objectives are lower semicontinuous, so minima exist whenever $k\le C_A(I)$. Silence gives the case $k=0$. This proves the projection in Corollary~\ref{cor:total} once necessity is established.

\subsection{Selecting overlap with an ideal key}
Write $\mathcal G$ for agreement of all active outputs, $\delta=\TV(P_{KFS},\operatorname{Unif}_M\otimes P_{FS})$, and
\begin{equation}\label{eq:overlap}
 s=\sum_{k,f,z}\min\{P(K=k,F=f,S=z,\mathcal G),P(F=f,S=z)/M\}.
\end{equation}
This is one minus the total variation distance to the ideal diagonal output with the actual public marginal. In particular $s\ge P(\mathcal G)-\delta$ by bounding the removed excess by the positive part of the marginal discrepancy. If $s>0$, select agreeing executions proportionally within each displayed fiber so their mass equals the minimum, and normalize by $s$. For the resulting law $Q$,
\[
 \frac{\dd Q}{\dd P}\le1/s,\qquad D(Q\Vert P)\le d=\log(1/s),\qquad
 H_Q(K\mid F,S)\ge\log M-d .
\]
For the last inequality, $Q_{KFS}\le P_{FS}/(Ms)$ pointwise, so
$D(Q_{KFS}\Vert\operatorname{Unif}_M\otimes P_{FS})\le d$ and one may discard the marginal divergence. This operation retains the private tables. Fixing them beforehand could destroy the entropy being measured.

Use weights supported on $\cB_A$. A message sent by $v$ is determined by $Z_v$ and the public history. In \eqref{eq:phi} the joint decrement is $\theta$ times the conditional message entropy. Only sets containing $v$ can contribute to the subtracted decrements, and each contributes at most that entropy times its weight. Thus for message $L$ and public past $D$ including $S$, the decrement is
\[
 \theta H_Q(L\mid D)-\sum_{B\ni v}\lambda_B H_Q(L\mid Z_{B^c},D)
 \ge -a_v H_Q(L\mid D).
\]
For a seed-dependent schedule apply this calculation separately given each seed, using its speaker, then average under $Q_S$. Append $K$ to $F$. Every $B^c$ contains an active vertex, so given $F,S$ and $Z_{B^c}$, $K$ is determined under $Q$. The final decrement is exactly $\theta H_Q(K\mid F,S)$. Thus Theorem~\ref{th:factor} yields
\begin{equation}\label{eq:finite}
 \theta\log M-\sum_v a_v b_v\le nH_\lambda+C_1\sqrt{nd}+C_2d .
\end{equation}
In fact one may replace the weighted sum of budgets by its average actual schedule charge under $Q_S$. For an individual hard budget each component is bounded separately. For a uniform hard total budget and equal prices the average sum is at most $b$ times the common price, even if different seeds maximize different senders' charges.

Write $\mathcal R$ for the extended region and $x=(n^{-1}\log M,(b_v/n)_v)$. Its $\ell^\infty$ distance to $\mathcal R$ is at most
\[
 D_n=C_1\sqrt{d/n}+C_2d/n .
\]
Indeed if $x$ lay outside $\mathcal R+[-D_n,D_n]^{1+|V|}$, separation from this closed convex set would give a finite-support normal of $\ell^1$ norm one. The cube adds exactly $D_n$ to its support, contradicting \eqref{eq:dual} and \eqref{eq:finite}. Clipping a negative key rate to zero preserves feasibility by silence at any nonnegative budgets and cannot increase distance from $x$. The same proof for a total charge uses normals $(\theta,-a)$ with $\theta+a=1$. Their lift to individual rates has norm $\theta+|V|a\le |V|$, so the total-rate distance is bounded by $|V|D_n$. In particular individual-rate distance at least $\Delta>0$ implies
\[
 s\le \exp\left[-n\min\left\{\frac{\Delta^2}{4C_1^2},\frac{\Delta}{2C_2}\right\}\right]
\]
with the first term omitted when $C_1=0$. This includes $s=0$. The bound proves necessity and exponential decay, completing Theorem~\ref{th:key}. The constants have no claim to sharpness. In particular hard budgets give the same limiting region at any fixed upper tolerances for disagreement and root secrecy defect whose sum is below one.

\paragraph{Vanishing entropy deficiency.}
For comparison the same first-order region holds with agreement tending to one and only $\log M-H_P(K\mid F,S)=o(n)$. Apply Theorem~\ref{th:factor} directly at $Q=P$. Each complementary set has an active decoder with error at most $\epsilon_n=P(\mathcal G^c)$, so the key decrement is at least
\[
 \theta(\log M-o(n))-\Lambda[h(\epsilon_n)+\epsilon_n\log M]
\]
by Fano's inequality. First take $\theta=1$ with unit coverage to see $\log M=O(n)$ from the finite source support. Then the correction is $o(n)$ for every normalized price and separation proves necessity. The constructed keys satisfy the deficiency condition by the conditional entropy coupling in Section~\ref{sec:horizon}. This comparison makes no exponential assertion for the weaker criterion.

\subsection{A different billing convention}
Consider instead a finite public tree where the sender and alphabet are determined by the public prefix and seed. Stopping must be publicly signaled. A reached node costs the logarithm of its alphabet size. Let $\ell_v$ be the realized cost at $v$. The key alphabet is fixed across all branches. In particular this convention differs from random-length key generation \cite{zhou}.

\begin{cor}[Expected discussion]\label{cor:expected}
For $\epsilon,\delta\in[0,1]$, bound the limsups of disagreement, root secrecy defect and $\E_P\ell_v/n$ by $\epsilon,\delta,R_v$, respectively. For $\eta=1-\epsilon-\delta>0$ the exact region consists of the $(k,R)$ such that $(k,R/\eta)$ satisfies Theorem~\ref{th:key}. Under an expected total budget the minimum is $\eta R_{\rm key}(k)$ on the same feasible key interval. If $\epsilon+\delta\ge1$ every finite nonnegative key rate is formally attainable at zero cost.
\end{cor}
\begin{proof}

Pad finished branches with singleton messages. The transcript argument charges $\E_Q\ell_v\le\E_P\ell_v/s$ and the edge simulation uses the publicly determined speaker at each prefix. Equivalently expand each tree level into slots for all possible speakers with deterministic outputs off the relevant branches, and use the conditional entropies in the lower bound. The conditional entropy at an inactive slot is zero, and a reached node contributes at most its log alphabet size times its selected reach probability. Apply \eqref{eq:finite} with $b_v$ replaced by $\E_P\ell_v/s$. For any $0<\zeta<\eta$, eventually $s\ge\eta-\zeta$. Thus $d$ stays bounded and, after division by $n$, all support inequalities hold in the limit with budgets $R_v/(\eta-\zeta)$. Send $\zeta\downarrow0$ and use closure. Equal prices give the total version.

For achievability when $\eta>0$ use an independent public flag. With probability $\eta$ run the good hard-budget protocol. With probability $\epsilon$ the root outputs a fresh uniform symbol and all other active terminals output a fixed symbol. With probability $\delta$ everyone outputs that fixed symbol. The latter two branches cost zero and affect respectively only agreement and secrecy. The flag is public, so the defects average. Each bad branch contributes its probability times $1-1/M$ to the corresponding defect. Only the good branch costs discussion and the key size never changes. If $\epsilon+\delta\ge1$, take just the two bad branches with probabilities $\alpha,1-\alpha$ where $\max(0,1-\delta)\le\alpha\le\min(1,\epsilon)$ and $M=\lceil e^{nk}\rceil$. This explains the degenerate case.
\end{proof}

\section{Flows, trees and trusted helpers}\label{sec:examples}
We specialize the pair-only formula \eqref{eq:total}. For clarity, the flow and tree descriptions below concern a total budget. The separate inequalities \eqref{eq:key} remain necessary for individual sender budgets.

\paragraph{Two active vertices.}
For $A=\{s,t\}$ any separating cut and its complement form a fractional partition. Thus feasible loads have every $s,t$ cut of capacity at least $k$. Max-flow/min-cut and removal of cycles give a path packing of weight $k$ using no greater loads. Conversely on a simple $s,t$ path, a set $B$ meeting the path contains at most $|B\cap V_{\rm path}|-1$ path edges. The total weight of sets meeting the path is at least two since no allowed set contains both endpoints. Summing the inequalities shows that the sum along the path of $1-\sum_{B\supseteq e}\lambda_B$ is at least one. Path packings therefore suffice. Indeed summing the path bound over a packing gives $C_A(t)\ge k$ for its loads. With any fixed edge orientation the objective becomes $\sum_e s_e(|x_e|)-k$ on value-$k$ signed flows $x$ satisfying flow conservation at helpers and $|x_e|\le I_e$. Cancel opposing path loads and discard cycles without increasing any cost.

\paragraph{All vertices active.}
For a partition into $p\ge2$ parts, give each part complement weight $1/(p-1)$. A crossing edge is contained in $p-2$ complements and an internal edge in $p-1$. The resulting condition is $\sum_{\partial\cP}t_e\ge(p-1)k$. Fractional spanning-tree packing \cite{nw,tutte} gives a weight-$k$ packing within $t$ by the following scaling argument. Replace each edge by $\lceil Nt_e\rceil$ parallel copies. Every partition has at least $(p-1)\lfloor Nk\rfloor$ crossing copies, so there are $\lfloor Nk\rfloor$ edge-disjoint spanning trees. Project to the original edges and give each tree weight $1/N$. A convergent subsequence of weights on the finitely many original tree types gives total weight $k$ within $t$. Conversely each unit spanning tree satisfies all the fractional constraints. To see this choose the omniscience rates $y_v=\deg_{\rm tree}(v)-1$. Indeed $y(V)=|V|-2$ and $y(B)\ge |E_{\rm tree}(B)|$ because every component of the induced proper forest has at least one edge to its complement. Thus the minimum becomes $(|V|-2)k+\min\sum_e r_e(t_e)$ over tree loads of total packing weight $k$.

\paragraph{A relay with a separate budget.}
On the path $s$--$h$--$t$ with active endpoints name the two edge loads $t_1,t_2$ in path order. Feasibility requires
\[
 y_s+y_h\ge t_1,\qquad y_h+y_t\ge t_2,\qquad
 y_s+y_h+y_t\le t_1+t_2-k ,
\]
where the last inequality is from \eqref{eq:key}. The last bound paired with each lower bound gives $t_i\ge k$. Adding the lower bounds gives $y_h\ge k$. With both endpoints rate-silent the sharp cost at $h$ is $k+q_1(k)+q_2(k)$, where $q_i(k)$ is the least directional cost on edge $i$ at $h$ with the other endpoint silent. The lower bound follows by downward disposal to $k$ on both edges. Set $t_1=t_2=y_h=k$ to attain it. In this case the public linear forms can just be the bitwise sum of the two equal-length strings, since each active vertex knows the other summand needed to recover the missing one. For identical symmetric binary pairs the relay can send in the one-way direction of Theorem~\ref{th:plane}. Here the endpoints can be strictly silent. At maximum key $k=1-h_2(p)$ each $q_i(k)=h_2(p)$ in bits since even the total edge price cannot be smaller. Hence the relay cost is $1+h_2(p)$ bits. Relocating this entire budget to the endpoints leaves zero capacity.

\paragraph{The triangle again.}
For three equal symmetric binary pairs with $0<p<1/2$ write $I=1-h_2(p)$ in bits. With all vertices active the maximum key rate is $3I/2$ by fractional tree packing. Put weight $I/2$ on each of the three spanning trees. The singleton partition bound forces all three loads to be $I$ at this key rate. Thus the minimum total discussion is $3-3I/2$ by \eqref{eq:total}. If vertex 1 is rate-silent, \eqref{eq:omni} gives $y_2\ge t_{12}$ and $y_3\ge t_{13}$, hence $k\le t_{23}\le I$. Take $t_{12}=t_{13}=I/2$, $t_{23}=I$ and $y_2=y_3=I/2$ to attain it using one-way codes from 2 and 3 on the first two edges, and either direction on edge 23. For strict silence at vertex 1, split the common string on edge 23 in half. Vertices 2 and 3 each publish their half added modulo two to their string on the edge to 1. Vertex 1 recovers both halves, while vertices 2 and 3 already hold them. The independent masks make the ideal public sums independent of the key. Vanishing rounding and extraction errors are harmless. In particular $y_2+y_3=I$ covers edge 23 and the total load is $2I$.

\subsection{A network where tree packing is insufficient}
Figure~\ref{fig:lai} uses the graph of Lai and Ho \cite[Fig.~2]{lai}. Vertices $1,2,3,4$ are active. Each edge now carries an independent symmetric binary pair with crossover $1/4$. In bits put $I=1-h_2(1/4)$. The exact capacity and its price are
\[
 k_{\max}=2I,\qquad R_{\rm key}(2I)=9-2I\simeq8.622556 .
\]
All nine edges must saturate even though no single leaf cut sees more than two of them.

\begin{figure}[!tbp]
\centering
\begin{tikzpicture}[scale=1.07, every node/.style={font=\small}]
\coordinate (1) at (0,0);
\foreach \a/\h/\l in {90/5/2,210/6/3,330/7/4}{\coordinate (\h) at (\a:1.75);}
\coordinate (2) at (150:3.15);\coordinate (3) at (270:3.15);\coordinate (4) at (30:3.15);
\foreach \w in {5,6,7}{\draw[line width=1.65pt,sea] (1)--(\w);}
\foreach \u/\w in {2/5,2/6,3/6,3/7,4/5,4/7}
 {\draw[line width=1.1pt,ink!75] (\u)--(\w);}
\foreach \p in {1,2,3,4}{\node[fill=ink,text=white,circle,minimum size=6mm] at (\p){\p};}
\foreach \p in {5,6,7}{\node[draw=sea,very thick,fill=white,text=sea,circle,minimum size=6mm] at (\p){\p};}
\end{tikzpicture}
\caption{Four active vertices (solid) and three trusted helpers (open). The three heavy spokes have loads $a_5,a_6,a_7$. Every tree joining all active vertices needs at least two helpers. The topology and its packing obstruction are due to Lai and Ho.}
\label{fig:lai}
\end{figure}

Normalize the loads and $y$ by $I$. A cut isolating any of $2,3,4$ gives an upper bound of two. With all edges full choose normalized $y=(1,0,0,0,2,2,2)$. If an allowed set contains $q$ helpers and omits vertex 1 it has at most $2q$ internal edges. If it contains 1 it misses some active leaf. For $q\le1$ the count is at most $1+2q$. For $q=2$ at least one chosen helper is adjacent to the missing leaf, and for $q=3$ two are. Thus the count is at most five and seven respectively. This proves feasibility.

\newpage
\paragraph{Why all nine loads are forced.}
Reaching two saturates all six leaf edges by their cuts. Let $a_i\le1$ be the loads from 1 to helper $i$ and $a=\sum_{i=5}^7 a_i$. The key bound gives $y(V)\le4+a$. For each leaf $j\in\{2,3,4\}$, the set $V\setminus\{j\}$ contains exactly four full leaf edges and all three edges from 1. Thus
\[
 4+a\le y(V)-y_j\le y(V)\le4+a.
\]
In particular $y(V)=4+a$ and $y_2=y_3=y_4=0$. Omitting vertex 1 gives $y(V)-y_1\ge6$, or $y_1\le a-2$. For each helper $i$ take the set consisting of 1, $i$ and the two leaves adjacent to $i$. It misses the third leaf, so $y_1+y_i\ge2+a_i$. Adding these three inequalities yields
\[
 6+a\le 3y_1+y_5+y_6+y_7=2y_1+y(V)=2y_1+4+a .
\]
Hence $y_1\ge1$ and $a\ge3$, forcing all edges to be full.

 In physical units the linear forms cost $7I$ bits and the nine full pair reconciliations cost $9(1-I)$ bits. These give the stated $9-2I$ bits by \eqref{eq:total}. A tree joining the active set must contain at least two helpers because no helper meets all three leaves. Such a tree therefore needs at least five edges, so a packing has weight at most $9I/5$. The graph and the routing obstruction are known. The discussion calculation uses the fact that every feasible capacity allocation saturates all edges, even against protocols interleaving all public messages.

\paragraph{Why cuts miss this cost.}
In normalized units, leave the six leaf loads at one and set each $a_i=2/3$. Consider the side of an active-separating cut opposite vertex 1. It contains one, two or three active leaves. A helper adjacent to $j$ of these leaves contributes at least $\min(j,2-j+2/3)$ to the cut, according to which side contains the helper. The three values of $j$ up to permutation are $(1,1,0)$, $(2,1,1)$ or $(2,2,2)$. The resulting minimum cut costs are $2$, $8/3$ and $2$, respectively. Thus every such cut permits the reduced loads. The simultaneous subset constraints above exclude them.

\parttitle{Part III}{One test against many alternatives}
\section{Simultaneous partition tests}\label{sec:test}
We return to pair observations only and take a nonempty finite family of alternatives. For the partition alternatives of Theorem~\ref{th:test}, independent edge experiments suffice. Their necessity is more subtle. Optimizing separately for each partition would allow the allocation of evidence to change after the alternative was named.

\paragraph{Scope of the comparison.}
The basic communication-constrained test was studied by Ahlswede and Csisz\'ar \cite{ac86}, and the multiterminal compression setting by Han \cite{han}. Compound testing with one compression and decision pair already occurs in Vu \cite[Theorem 1]{vu}, with a two-observer compression model and families that also allow changes of marginal laws. Zhao and Lai \cite{zl} study cascaded encoders and a detector. Other models have one sensor and multiple decision centers \cite{swt,ewz}. Hamad, Wigger and Sarkiss \cite[Theorem 5]{hws} give a strong converse for a multihop problem with a Markov null and a product alternative. Here the public speakers may alternate arbitrarily often, and even the bipartition across which independence holds can change with $j$. For the three triangle isolations, no nontrivial cut is independent in all three alternatives. Every edge remains informative in one of them.

\subsection{Construction}
Take $t$ as in \eqref{eq:test} and run the scalar testing codes of Section~\ref{sec:main} independently, approaching rate $s_e(t_e)$ and exponent $t_e$. Use independent randomness across edges. On each edge, finish all scheduled subblocks, using the default indices on failure. Each endpoint then reports a single bit, the conjunction of its local checks over all subblocks of that edge. Silence subblocks pass automatically. Taking the conjunction at the end gives the same decision as reporting every flag separately and costs at most $2|E|\log 2$ nats in total, even with time sharing. The common decision accepts precisely if every edge accepts. Under alternative $j$ the exact acceptance probability is
\[
 \beta_j=\prod_{e\in\partial\cP_j}\beta_e
           \prod_{e\notin\partial\cP_j}p_e,
\]
where $p_e,\beta_e$ are the null and independent-pair acceptance probabilities. The $p_e$ tend to one. This proves the simultaneous exponents with one decision. Silence covers zero allocations and diagonal approximation handles boundary points. Using the scalar tests directly is important. A total variation error tending to zero can be much larger than the intended miss probability.

\subsection{Reassembling an accepted transcript}
First fix all seeds, including private tables. Append the detector bit to $F$ at a cost of at most $\log2$. Write $Z$ here for all the source observations. For each possible leaf $f$ the set of compatible observations is a rectangle $\prod_v B_v(f)$ on the ambient Cartesian space, since each message imposes a condition only at its sender once the prefix is known. This includes the final detector decision. Zeros of the source law do not affect this fact.

Write $F$ for this augmented record and $\mathcal A$ for acceptance. When $p>0$ set $Q=P^n(\cdot\mid\mathcal A)$ and $d=D(Q\Vert P^n)=\log(1/p)$. Throughout this proof $Z$ denotes the whole block and $P_{Z_C}^n$ the original block marginal. Conditioning leaves the same divergence on adjoining $F$, a deterministic function. For each partition form a new law
\[
 G_j(f,z)=Q_F(f)\prod_{C\in\cP_j}Q_{Z_C\mid F}(z_C\mid f).
\]
It preserves the joint marginals of each part with the transcript. Each sampled part lies in $\prod_{v\in C}B_v(f)$ with probability one. Induction through the prescribed messages keeps the reassembled sample in the accepted leaf $f$, even if it now has zero probability under the null. Its alternative probability is positive, since every part has positive original marginal probability. In particular $F$ remains deterministic given $Z$. Define $\TC_j(Z\mid D)=\sum_{C\in\cP_j}H(Z_C\mid D)-H(Z\mid D)$ and use $\Delta_Q$ for the decrease on revealing $F$ under $Q$. Since $H_{G_j}(Z)=H_Q(F)+\sum_C H_Q(Z_C\mid F)$, expansion against the product reference gives
\begin{align}
 D((G_j)_Z\Vert (P^{(j)})^n)
 &=\Delta_Q\TC_j+\sum_{C\in\cP_j}D(Q_{Z_C}\Vert P_{Z_C}^n),\\
 \log(1/\beta_j)&\le\Delta_Q\TC_j+|\cP_j|d .\label{eq:glue}
\end{align}
Indeed the cross entropy against the product law is $\sum_C[H_Q(Z_C)+D(Q_{Z_C}\Vert P_{Z_C}^n)]$, and $\sum_C I_Q(Z_C;F)-H_Q(F)=\Delta_Q\TC_j$. The last line uses data processing to the acceptance bit, which equals one under $G_j$, and bounds each marginal divergence by $d$.

Equivalently, under the alternative, conditioning on $F=f$ preserves independence across parts by the same rectangle property \cite[Lemma 6]{twci}. Thus in the chain rule for $D(Q\Vert(P^{(j)})^n)$ the divergence of the transcript laws is at least $\log(1/\beta_j)$ and the remaining conditional divergence is at least $\TC_{j,Q}(Z\mid F)$. Expanding the original divergence as $\TC_{j,Q}(Z)+\sum_C D(Q_{Z_C}\Vert P_{Z_C}^n)$ gives \eqref{eq:glue} again. This is the familiar conditional independence testing argument. For other uses of accepted rectangles and selected laws see \cite{st,hws}. Crucially the selected null law in every decrement is the \emph{same} $Q$.

\subsection{One support inequality for all alternatives}
One-part alternatives have $\beta_j=p$ and zero target exponent whenever acceptance stays bounded below. We keep them in the sums using $\TC_j=0$ and omitting the empty complement from the cover. Let $m$ be the number of alternatives and $v_0=|V|$. Take prices $\tau_j,a\ge0$ with $\sum_j\tau_j+a=1$ and put
\[
 q=\sum_j\tau_j(|\cP_j|-1),\quad
 w_e=\sum_{j:e\in\partial\cP_j}\tau_j,\quad
 g=\sum_j\tau_j|\cP_j|.
\]
Consider $\Phi=\sum_j\tau_j\TC_j-aH(Z)$. In the notation of \eqref{eq:phi} this is precisely
\[
 \theta=q-a,\quad a_v=a,\quad
 \lambda_B=\sum_{j}\sum_{\substack{C\in\cP_j\\V\setminus C=B}}\tau_j,\quad
 c_e=w_e-a .
\]
Indeed
\[
 \TC_j=(|\cP_j|-1)H(Z)
        -\sum_{C\in\cP_j} H(Z_{V\setminus C}\mid Z_C).
\]
Every vertex belongs to $|\cP_j|-1$ part complements and an edge belongs to one fewer when it crosses. Thus the cover weights sum to $q$ at each vertex, and no normalization or sign condition on $\theta$ has yet been imposed. Since $F$ is a deterministic function of $Z$, $\Delta_Q H(Z)=H_Q(F)\le b+\log2$. Subtraction of the communication price in \eqref{eq:glue} therefore gives
\[
 \sum_j\tau_j\log(1/\beta_j)-ab\le \Delta_Q\Phi+gd+a\log2.
\]
For $\theta>0$ apply Theorem~\ref{th:factor} after dividing all weights by $\theta+|V|a$. Each edge contributes
\[
 h_e(w_e-a;a,a)=\max_{0\le t\le I_e}\{w_et-a s_e(t)\}.
\]
This also holds at $a=0$ since every $s_e$ is finite on its closed interval. For $\theta\le0$ we can dispense with the transcript bound. A deterministic local message decreases $\TC_j$ by the sum of its mutual informations with the parts given the past, less its conditional entropy. This is at most $(|\cP_j|-1)$ times that entropy. Hence $\Delta_Q\Phi\le(q-a)H_Q(F)\le0$ and $w_e\le q\le a$ makes every edge maximum zero. In both cases put
\begin{align*}
 H(\tau,a)&=\sum_e\max_{0\le t\le I_e}\{w_et-a s_e(t)\},\\
 K_1&=(v_0-1)C_1,\qquad K_2=(v_0-1)C_2+v_0 ,
\end{align*}
where $C_1,C_2$ are from Theorem~\ref{th:factor} with $\mathcal J$ empty. Since $\theta+v_0a=q+(v_0-1)a\le v_0-1$ and $g\le v_0$, rescaling in the positive case gives the uniform deterministic estimate
\begin{equation}\label{eq:testsupp}
 \sum_j\tau_j\log(1/\beta_j)-ab
 \le nH(\tau,a)+K_1\sqrt{nd}+K_2 d+a\log2 .
\end{equation}

\paragraph{Restoring the seeds.}
Now let $p$ and $\beta_j$ denote the averaged probabilities for a randomized protocol with $m$ alternatives. For $p>0$ exclude seeds with any $\beta_{j,s}>2m\beta_j/p$. By Markov's inequality and a union bound their total probability is at most $p/2$. The remaining seeds therefore contribute at least $p/2$ to the average acceptance, so some remaining seed has $p_s\ge p/2$. The strategy-table representation makes this a finite choice, and the hard total budget holds for that seed. For this one seed, simultaneously for every $j$,
\[
 \log(1/p_s)\le d+\log2,\qquad
 \log(1/\beta_j)\le\log(1/\beta_{j,s})+d+\log(2m).
\]
All these quantities are finite by absolute continuity of the null with respect to each alternative. Apply \eqref{eq:testsupp} at the selected seed. With $d=\log(1/p)$ and $\sum_j\tau_j\le1$ we obtain
\begin{align}
 \sum_j\tau_j\log(1/\beta_j)-ab
 &\le nH(\tau,a)+B_n(d),\label{eq:randomtest}\\
 B_n(d)&=K_1\sqrt{n(d+\log 2)}+(K_2+1)(d+\log2)+\log(2m).\nonumber
\end{align}
The final term covers simultaneous seed selection. The $\log2$ for the detector bit is included in $(K_2+1)\log2$.

\paragraph{Conclusion.}
The proposed region extended downward in the exponents is closed and convex by compactness of the allocation box and convexity of the costs. Its support in direction $(\tau,-a)$ is the sum of independent maxima in \eqref{eq:testsupp}. Indeed for a fixed $t$ take each exponent at its cut sum and the rate at its minimum, then maximize separately on each closed interval. These are all the finite-support directions up to rescaling. Hence the cube separation argument of Section~\ref{sec:key} bounds the $\ell^\infty$ distance to the region by $B_n(d)/n$. Clipping any negative exponent to zero preserves feasibility. When $p$ is bounded below the bound tends to zero. For limsup and liminf targets the support inequalities pass to the limit because all prices are nonnegative. If the distance is at least $\Delta>0$, then for sufficiently large $n$,
\[
 p\le e^{-n\kappa},\qquad
 \kappa=\min\left\{\frac{\Delta^2}{64\max(K_1,1)^2},
                         \frac{\Delta}{8(K_2+1)}\right\}.
\]
Indeed $d/n<\kappa$ would give $B_n(d)/n\le K_1\sqrt\kappa+(K_2+1)\kappa+o(1)<\Delta$. The construction and this converse prove Theorem~\ref{th:test}.

\section{A single broken edge}\label{sec:cycles}
The alternative indexed by $e$ now replaces $\mu_e$ by $\mu_{e,X}\otimes\mu_{e,Y}$. All other edge laws and independence across edges are preserved. The block law is the $n$-fold product under each hypothesis. The detector and the uniform hard total charge are as in Theorem~\ref{th:test}. Require one test with null acceptance tending to one and $\liminf_n n^{-1}\log(1/\beta_e)\ge I_e$ for every $e$. For this section $\log$ means $\log_2$. This is the centralized value by the likelihood argument of Section~\ref{sec:main}. Write $R_{\rm full}$ for the infimum of the limiting upper hard total discussion rate. All rates, entropies and exponents, including $s_e$ and $I_e$, are in \emph{bits}. Let $m=|E|$, $r=|V|-\#\{\text{components}\}$, including isolated vertices, and
\[
 W(G,w)=\max_{F\text{ spanning forest}}\sum_{e\in F}w_e .
\]

We use the same notation $W$ with nonnegative weights, so allowing nonspanning forests gives the same maximum. When there are no edges the test can accept unconditionally at zero cost. The graph describes which observations are shared or correlated. Deterministic equality testing with one string at each vertex and communication only along graph edges \cite{aes} has different inputs and different communication constraints.

\begin{theorem}[Forest price]\label{th:forest}
For arbitrary independent finite observation pairs,
$R_{\rm full}\ge W(G,(s_e(I_e))_e)$. When each pair consists of two copies of the same random variable $W_e$,
\[
 R_{\rm full}=W(G,(H(W_e))_e).
\]
The lower bound allows nonlinear interactive protocols.
\end{theorem}
\begin{proof}
Fix one spanning forest. In the forest experiment, generate all observations outside that forest as public randomness with their original joint law. The protocol can ignore the extra information and simulate its original execution at each vertex. This preserves the null and every alternative indexed by a forest edge, with a common protocol. In the forest each single break is a partition alternative. Remove the edge and separate the two pieces of its tree, placing all other trees intact on either side. This cut crosses exactly that edge. Full exponents in Theorem~\ref{th:test} force every forest edge to saturate, giving the asserted bound including exponential decay of null acceptance below the threshold. Maximize over forests.

For shared observations the edge discussion for extraction is zero. To attain the lower bound, first consider binary labels of lengths $\ell_e$ at both endpoints. Form layers by sorting the distinct positive lengths $0<a_1<\dots<a_s$, with $a_0=0$. At layer $j$ work on the graph $G_j$ of edges with $\ell_e\ge a_j$, using coordinates $a_{j-1}+1,\ldots,a_j$. In each nontrivial component choose a root. Each other vertex sends the bitwise sum modulo two of its incident strings in that layer. The root adds its own sum and checks for zero. Broadcast the flags at a bounded total cost. Each check equals the sum of the endpoint differences in its component. The number of bits apart from flags is
\begin{equation}\label{eq:layers}
 \sum_j (a_j-a_{j-1})\operatorname{rank}(G_j)=W(G,\ell).
\end{equation}
Here rank is the size of a spanning forest. Every forest takes at most $\operatorname{rank}(G_j)$ edges in $G_j$. Greedy selection in decreasing order, skipping a new edge if it creates a cycle, simultaneously attains these bounds since the selected edges in each $G_j$ form a maximal forest there. Summing the layer lengths recovers the weight. Any remaining zero-weight edges needed to span cost nothing.

For a general shared source take typical sets $T_e$ of probability tending to one with each atom between $2^{-n(H_e+\delta_n)}$ and $2^{-n(H_e-\delta_n)}$, $H_e=H(W_e)$, for a common $\delta_n\downarrow0$. Encode injectively on $T_e$ in $\lceil n(H_e+\delta_n)\rceil$ bits. Reject on any atypical endpoint via local flags. Under the null matching labels always pass. Under alternative $e$ all other differences are zero, so the checks require equality of every encoded bit of $e$. The miss probability is exactly
\[
 \left(\sum_{x\in T_e}P(W_e^n=x)^2\right)
 \prod_{f\ne e}P(W_f^n\in T_f).
\]
Writing $P(T_e)=P(W_e^n\in T_e)$, the first factor lies between $P(T_e)2^{-n(H_e+\delta_n)}$ and $2^{-n(H_e-\delta_n)}$. This gives exponent $H_e$, including $H_e=0$. Since $W$ is the maximum of finitely many linear forms, $W(G,\ell)/n\to W(G,H)$ by continuity. There are at most $m$ layers and a bounded number of component flags. This proves the limiting cost.
\end{proof}

\begin{theorem}[Noisy cycle saving]\label{th:noise}
On edge $e$ let $X_e$ be a fair bit and $Y_e=X_e+N_e$ modulo two with independent Bernoulli noise of parameter $0<p_e<1/2$. Set $I_e=1-h_2(p_e)$. Then
\begin{equation}\label{eq:noisy}
 r\le R_{\rm full}\le \sum_e h_2(p_e)+W(G,I)
 =m-\left(\sum_e I_e-W(G,I)\right).
\end{equation}
For equal crossover $p$ the upper endpoint is $r+(m-r)h_2(p)$. Every cycle yields a strict saving over the $m$ bits required by separate full-exponent tests.
\end{theorem}
\begin{proof}
Each $s_e(I_e)=1$ by Theorem~\ref{th:plane}, giving the lower bound. We use linear source coding with side information \cite{sw,csi}. For the upper bound orient each edge and work first on just one of them, suppressing $e$. The use of linear syndromes for binary distributed inference follows the K\"orner--Marton tradition \cite{km,hk}. We need an exact distribution after a break even on decoder failures. All maps in the next construction are over $\mathbb F_2$. Choose a full-rank $k\times n$ matrix $H$ and a complement $L$ of $\ell=n-k$ rows so $x\mapsto(Hx,Lx)$ is bijective. For every syndrome $s$ prescribe a representative $d(s)$ with $Hd(s)=s$. Here $X,Y,N$ denote $n$-vectors and $S$ in this local calculation denotes the syndrome, separate from any independent design seed. The tail sends $S=HX$ on its block. The head and the two endpoints respectively form
\[
 \widehat X=Y+d(S+HY),\qquad K=LX,\qquad \widehat K=L\widehat X .
\]
The difference $D=\widehat K+K=L[N+d(HN)]$ is independent of $(S,K)$ under the null. Under the alternative $N$ is uniform independent of $X$. Conditional on $HN$, $LN$ is uniform, hence $D$ is exactly uniform. In particular $S,K,\widehat K$ are then mutually independent uniforms. The section formula is used even on decoding failures.

Choose $k/n\to h_2(p)$ with a vanishing positive slack and choose a typical noise representative wherever it is unique. For example take a typical set of probability $1-o(1)$ and size at most $2^{n(h_2(p)+\delta_n)}$, with $\delta_n\downarrow0$ slowly and $n\delta_n\to\infty$. Take $k=\lceil n(h_2(p)+2\delta_n)\rceil$ for large $n$. For a matrix of independent fair entries any two distinct noise words collide with probability $2^{-k}$. Thus the expected error is at most the atypical probability plus the typical set size times $2^{-k}$. By a union bound over nonzero left null vectors the probability of rank deficiency is at most $2^{k-n}$. Thus full-rank designs with error tending to zero exist. Under the null $\widehat K=K$ exactly when $\widehat X=X$, by invertibility.

Use independent edge designs and run the layers of \eqref{eq:layers} on the residual strings $K,\widehat K$. Null acceptance tends to one by the union bound. The flags for passing a layer only report the root checks. Under alternative $e$, conditional on all other edges, each bit of $D_e$ enters exactly one check. The checks containing that edge prescribe exactly one value for the full uniform vector $D_e$. All other checks pass whenever the remaining decoders are correct. If their null error probabilities are $\epsilon_f$, then
\[
 (1-\sum_{f\ne e}\epsilon_f)2^{-\ell_e}\le\beta_e\le 2^{-\ell_e}.
\]
The exponent is therefore $I_e$ regardless of how slowly the other error probabilities vanish. The syndrome lengths add, and \eqref{eq:layers} gives the remaining charge since $\ell_e/n\to I_e$. A forest has $r$ edges, so when $m>r$ and all $I_e>0$, $W(G,I)<\sum_e I_e$. This proves \eqref{eq:noisy}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.48cm,y=1cm,every node/.style={font=\small}]
\foreach \y/\len/\name in {2.5/2/{1},1.5/3.5/{2},.5/5/{3}}{
\node[anchor=east] at (0,\y){edge \name};
\draw[fill=sea!18,draw=sea] (0,\y-.24) rectangle (2,\y+.24);
\ifdim\len pt>2pt \draw[fill=ink!13,draw=ink] (2,\y-.24) rectangle (\len,\y+.24);\fi}
\draw[densely dashed] (2,0)--(2,3.1) (3.5,0)--(3.5,3.1);
\foreach \x/\labeltext in {0/0,2/I_1,3.5/I_2,5/I_3}{\node[below] at (\x,-.03){$\labeltext$};}
\node[sea] at (1,3.35){cycle};
\node[ink] at (2.75,3.35){path};
\node[ink] at (4.25,3.35){one edge};
\node[anchor=west,sea] at (5.2,2.5){rank 2 on $[0,I_1]$};
\node[anchor=west,ink] at (5.2,1.5){rank 2 on $(I_1,I_2]$};
\node[anchor=west,ink] at (5.2,.5){rank 1 on $(I_2,I_3]$};
\end{tikzpicture}
\caption{Residual layers for a triangle with $I_1\le I_2\le I_3$. Width times rank gives $2I_1+2(I_2-I_1)+(I_3-I_2)=I_2+I_3$ bits per sample. Only the common layer admits a saving, of $I_1$ bits per sample.}\label{fig:residual}
\end{figure}

\subsection{Exactly which restrictions give equality?}\label{sec:restricted}
Consider a connected graph with at least one edge and common parameter $p$. Fix the detector vertex $v_*$. We now restrict both phases. The one-vertex graph with no edges already has price zero.
\begin{enumerate}
\item The first phase sends only one full-rank binary linear syndrome $S_e=H_eX_e$ per oriented edge of length $k_{n,e}$, which may vary across edges. Each head must reconstruct the tail block with vanishing null error. Before seeing the data, prescribe a complement $L_e$ making $(H_e,L_e)$ invertible and a function $d_e$ with $H_ed_e(t)=t$ for every syndrome $t$. On \emph{every} input including failures require
\[
 \widehat X_e=Y_e+d_e(S_e+H_eY_e),\qquad
 K_e=L_eX_e,\qquad \widehat K_e=L_e\widehat X_e .
\]
No failure flag, alternative fallback or data-dependent relabeling is allowed. An independent public seed may select the prescribed designs with fixed orientations, dimensions and charged schedule.
\item The second phase uses only the residual endpoint strings, public syndromes and seed. Each transmitted bit is a binary linear form in that sender's local residuals and earlier linear messages. Its coefficients may depend on the syndromes and seed, and must be fixed before the first residual message. The sender slots and lengths are fixed across seeds and syndrome values, and redundant rows are charged. There are no other messages. Only the final detector may make an arbitrary randomized decision from its local residuals and the public record. All parties discard raw blocks and decoder representatives before this phase.
\end{enumerate}
\begin{prop}\label{prop:fixed}
Within this architecture the exact price is $mh_2(p)+(|V|-1)(1-h_2(p))$ bits.
\end{prop}
\begin{proof}
Write $\ell_e=n-k_{n,e}$. First suppose the residuals on each healthy edge are identical uniform $\ell_e$-bit strings and the broken edge has independent uniform copies. Fix syndromes and design. Subtract earlier rows from each transmitted row, an invertible triangular transformation leaving only local rows. Include the detector's own residual coordinates in its observation. The null observation is uniform on a subspace $W_0$. Under alternative $e$ it is uniform on a larger space $W_e$, since an independent uniform perturbation can be added at either endpoint. Choose an endpoint $v\ne v_*$. The perturbation enters only its $c_v$ local rows. Hence
$\dim W_e-\dim W_0\le\min(\ell_e,c_v)$. The uniform law on $W_e$ assigns mass $2^{\dim W_0-\dim W_e}$ to $W_0$, with conditional law uniform there. Thus for any acceptance function with values in $[0,1]$, ideal null acceptance $a$ implies ideal alternative acceptance at least $a\,2^{-\min(\ell_e,c_v)}$.

For actual residuals, condition on the design. The syndrome vector has the same uniform product law under every hypothesis. Given design and syndromes the tail labels remain independent uniforms, and independent of every residual difference, by the prescribed section rule. Under the null all differences vanish with probability tending to one on average, independently of the uniform labels and syndromes. Thus the averaged ideal acceptance tends to one. Under alternative $e$ retain just the event that all other differences vanish. Its conditional probability $b_{-e}$ tends to one on average and leaves precisely the ideal alternative experiment. The actual miss probability is at least
$\E[b_{-e}a]\,2^{-\min(\ell_e,c_v)}$, with expectation over designs and syndromes, and $\E[b_{-e}a]\to1$. This multiplicative estimate avoids subtracting an error of unknown exponential order. The full exponent forces $\ell_e/n\ge1-h_2(p)-o(1)$ and $c_v/n\ge1-h_2(p)-o(1)$ for every nondetector vertex. Indeed every nondetector vertex $v$ has an incident edge to which this argument applies, and $c_v$ does not vary across the averaging. Reliable reconstruction gives, with $C$ the design seed,
\[
 n h_2(p)=H(X_e\mid Y_e,C)\le k_{n,e}+H(X_e\mid Y_e,C,S_e)=k_{n,e}+o(n)
\]
by Fano's inequality in bits. The first bound on $\ell_e$ forces $k_{n,e}/n\le h_2(p)+o(1)$, hence $k_{n,e}/n\to h_2(p)$ separately on every edge. Add $\sum_e k_{n,e}$ and at least $\sum_{v\ne v_*}c_v$ bits. The connected homogeneous construction in Theorem~\ref{th:noise} uses $v_*$ as the sole root in a single residual layer. Each other vertex sends its local residual sum, and $v_*$ alone checks it with its own sum. This needs no flags and attains the stated price.
\end{proof}

\paragraph{Why a prescribed section matters.}
On one edge take $\ell=\lceil\sqrt n\rceil$, $k=n-\ell$, a typical noise set $\mathcal T$ and a good matrix as before. Put $t=S+HY$. For $t\in H(\mathcal T)$ fix a typical representative $d(t)$ with $Hd(t)=t$. Define
\[
 \widehat X=\begin{cases}
 Y+d(t),&t\in H(\mathcal T),\\
 \text{the unique }x\text{ with }(Hx,Lx)=(S,0),&t\notin H(\mathcal T).
 \end{cases}
\] This alternative decoder remains reliable under the null and always returns a word of syndrome $S$. With the head deciding, accept exactly when $\widehat K\ne0$, with no residual messages. Null acceptance tends to one. Under the alternative,
\[
 \beta=(1-2^{-\ell})\,|H(\mathcal T)|\,2^{-k}\le 2^{-k+n(h_2(p)+o(1))}.
\]
Indeed $S+HY=HN$ is uniform on all $k$ bits under the alternative. On the representative branch $\widehat K$ is uniform conditional on this syndrome by the independent uniform $K$ at the tail, and on the fallback branch $\widehat K=0$. Under the null the rejection probability is at most decoding error plus $2^{-\ell}$. Thus full exponent is possible with sublinear residual length in this altered model. The total price tends to one, consistent with the single-edge optimum. This example invalidates the rank argument for arbitrary reliable decoders.

This restricted equality makes no assertion about linear schemes for other distributed tests. In particular one-way dependence testing and critical rates of quantization and binning \cite{wu,wat}, and equal-rate linear sketches sent to a central detector \cite{gct}, impose different information constraints. Nor does a vanishing total variation error in converting a noisy pair to an ideal shared label suffice for this proof. Subtracting even $1/n$ from an ideal lower bound of order $2^{-nI_e}$ could erase it entirely. The exact conditional mixture is what permits the rank argument.

\subsection{The remaining distinction}
On a triangle with common $p$, the three alternatives isolating a vertex together cost exactly three bits at full exponents. An announced vertex costs two. For a single unknown broken edge, \eqref{eq:noisy} instead gives
\[
 2\le R_{\rm full}\le2+h_2(p)<3 .
\]
Why not send raw parity sums at the lower endpoint? Orient each edge from the smaller index to the larger one. Vertices 1 and 2 send $X_{12}+X_{13}$ and $Y_{12}+X_{23}$ modulo two. Vertex 3 adds both messages to $Y_{13}+Y_{23}$, obtaining the parity of the three noises. Under the null this bit has parameter $q=(1-(1-2p)^3)/2$, and under any single break it is fair. The two local bits and the first message are jointly uniform independently of the noises, since for fixed noises they are an invertible affine transform of the three tail bits. Together with the parity they determine the second message. The best exponent for this two-bit scheme is therefore $1-h_2(q)<1-h_2(p)$. The scheme detects a break but loses part of the exponent.

More generally, Figure~\ref{fig:residual} shows the saving for unequal crossovers. For equal crossovers the upper bound is sharp under the restrictions of Proposition~\ref{prop:fixed}. Its unrestricted sharpness is open here. A general protocol may interleave reconciliation and tests or give its detector information that a residual representation discards. The difference between an unknown partition and an unknown edge persists at every positive crossover below one half, even though both tasks have the same graph and the same local marginals.

\section{Scope and open questions}\label{sec:open}
The quantity $s_e(t)$ has two operational meanings in this paper. It is the local charge before subtracting the final common key, and the full cost of a scalar independence test at exponent $t$. For the network tasks the allocation constraints differ. A trusted helper changes the admissible fractional partitions. A testing alternative selects which edge exponents add. In both cases the same conditional entropy bound enforces simultaneous feasibility.

The single-edge example identifies a limit of that reasoning. On a cycle of informative pairs, independence across a partition cannot preserve all the unbroken correlations while discarding the chosen one. A test can then use a single parity check for several possible changes. The unrestricted price remains open here even for the noisy triangle. A proof of the upper endpoint as an optimum would have to account for the cost of processing noise without assuming separate reconciliation. A construction below it would have to depart from at least one restriction in Proposition~\ref{prop:fixed}.

There is also a distinction between separate charges and a total charge. The binary envelope computes the latter for a pair. To evaluate arbitrary individual budgets, the directional support at unequal prices still enters. An explicit unequal-price binary envelope would turn that remaining input of Theorem~\ref{th:key} into a direct calculation. Our proofs allow trusted helpers and an observer of the public record. If a helper is untrusted or the observer has side information, independence of the key from the public record alone no longer suffices. The error constants in Theorem~\ref{th:factor} stay bounded on fixed alphabets as individual atoms vanish. This leaves open both the best exponential decay outside the region and the second-order rate corrections at its boundary.

\section*{Authorship and use of AI}
This manuscript is a mix of human-written and AI-generated material. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\clearpage
\begingroup
\raggedright

\endgroup

\end{document}